\documentclass[11pt]{article}
\newcommand{\PaperTitle}{Simultaneous large values of random Fourier sums}
\newcommand{\TitleLines}{Simultaneous large values\\[2pt] of random Fourier sums}
\newcommand{\ShortTitle}{Simultaneous large values of random Fourier sums}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,top=27mm,bottom=29mm,left=29mm,right=29mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor,booktabs,enumitem,fancyhdr}
\usepackage{titlesec}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182E42}
\definecolor{link}{HTML}{155474}
\hypersetup{colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,
  pdfauthor={Brice Pouly},pdftitle={\PaperTitle},bookmarksnumbered=true,bookmarksopen=false}
\setlist{nosep,topsep=.4em,leftmargin=*}
\titleformat{\section}{\normalfont\large\bfseries\color{ink}}{\thesection}{.8em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.8ex plus .9ex minus .3ex}{1.3ex plus .4ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.8ex plus .2ex}
\newcommand{\frontmatterRMF}{%
 \thispagestyle{plain}
 \begin{center}
 {\LARGE\bfseries\color{ink}\TitleLines\par}
 \vspace{.9em}{\large Brice Pouly\par}
 \vspace{.45em}{\small Research and writing with AI assistance\par}
 \end{center}\vspace{.25em}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}

\DeclareMathOperator{\Var}{Var}

\newcommand{\eps}{\varepsilon}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}

\newcommand{\T}{\mathbb T}
\newcommand{\one}{\mathbf1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\D}{\mathbb D}
\newcommand{\pt}{\mathcal P}
\newcommand{\sg}{\mathcal G}
\newcommand{\wt}{\widetilde}
\newcommand{\ind}{\mathrm{ind}}
\newcommand{\clip}{\operatorname{clip}}
\newcommand{\lgk}{\ell_k}
\newcommand{\LK}{L_K}

\newcommand{\Real}{\operatorname{Re}}
\newcommand{\Jk}{J_k}
\newcommand{\hm}{\mathcal H}

\begin{document}
\frontmatterRMF
\begin{abstract}
Given several random Fourier sums with the same independent
uniform phases, can one choose a single time at which every
sum is large on the scale of its own expected maximum?
For a fixed number of sums on a real interval, the probability
of failure at a fraction $r$ of the maxima is $O(r)$.
On compact sets $I$ of positive measure in locally compact
abelian groups with $|I-I|/|I|\le K$, the largest possible
failure probability has order $\min\{1,r+r^2\log(2K)\}$ for
any fixed number of sums at least two. The upper bound
allows Banach space coefficients. For $K\ge2$ two fixed
dilates of one Dirichlet polynomial on the primes suffice
for the lower bound on the line.
We select a time for independent copies by comparing the
costs of short lists of points, then recover the common
phases by a random mixture. If at one time every unit
scalar projection has sufficiently small $L^q$ norm
compared with the mean maximum of its row, for an integer
$q\ge\max\{2,\log(2K)\}$, the bound improves to
$(Cr)^{c q}$. The proof uses reversibility of small random
rotations and an exponential bound at a fixed fraction
for common Rademacher signs. The upper bounds allow
arbitrary bounded deterministic targets. We apply them
to random multiplicative sums up to $X$ after conditioning
on all prime values up to $X/2$.
\end{abstract}
\begingroup
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.2em}}
\makeatother
\small
\tableofcontents
\endgroup
\clearpage
\section{One time for several sums}\label{sec:question}

Let $f$ be a Steinhaus random multiplicative function. Its
values at the primes are independent uniform points of the
unit circle, and its values elsewhere follow by complete
multiplicativity. Write $p_j$ for the $j$th prime and put
\begin{equation}\label{eq:prime}
       D_N(u)=\sum_{j=1}^N f(p_j)p_j^{-\ii u}.
\end{equation}
Consider $D_N(2t)$ and $D_N(3t)$ as $t$ ranges over a fixed
closed bounded interval of positive length. Even if we know the
size of each maximum, the two maximizing times could be far
apart. The two sums also use exactly the same randomness.
Can we choose a single $t$ at which both moduli exceed a
fixed fraction of their respective expected maxima?

The fraction can be chosen using just the desired probability
of success. For instance, to allow a failure probability of
$\epsilon$ one can take $c\epsilon$ with an absolute $c>0$,
independently of $N$ and of both endpoints. Replacing the
interval by a union of intervals changes the answer. The same
pair of dilates will tell us how much.

\subsection{The common fraction}

Throughout, $G$ is a second countable locally compact abelian
group, written additively, and $I\subset G$ is compact with
positive Haar measure $|I|$. Write
\[
             K_I=\frac{|I-I|}{|I|},
       \qquad I-I=\{x-y:x,y\in I\}.
\]
A translate of $I$ lies in $I-I$, so $K_I\ge1$.
It is $2$ for a real interval of positive length and $1$ for
a compact group taken in full. Write $\log$ for the
natural logarithm and $\log_2 x=(\log x)/\log 2$.

Choose $k$ complex Banach spaces $E_i$, vectors $a_{ij}\in E_i$
and continuous characters $\chi_{ij}:G\to\T$, where
$\T=\{z\in\C:|z|=1\}$, $1\le i\le k$, $1\le j\le N$.
Let $Z_1,\ldots,Z_N$ be independent uniform points of $\T$.
Define
\begin{equation}\label{eq:rows}
       F_i(t)=\Big\|\sum_{j=1}^N a_{ij}Z_j\chi_{ij}(t)\Big\|,
       \qquad M_i=\EE\max_{t\in I}F_i(t).
\end{equation}
We call \eqref{eq:rows} a row. All rows use the same $Z_j$.
Zero coefficients allow arbitrary overlaps among the sets of
variables used. The characters may differ from row to row,
repeat or be trivial. We discard identically zero rows and put
\begin{equation}\label{eq:common}
       R_I=\max_{t\in I}\min_{1\le i\le k}\frac{F_i(t)}{M_i}.
\end{equation}
The numerator and the expectation in the denominator refer
to different stages of the experiment. The $M_i$ are fixed
before the phases are drawn.

More generally, suppose there is a target to avoid in each
row at every time. For bounded deterministic functions
$y_i:I\to E_i$, write
\begin{equation}\label{eq:targetsums}
 F_i^y(t)=\Big\|y_i(t)+\sum_j a_{ij}Z_j\chi_{ij}(t)\Big\|,
 \qquad R_I^y=\sup_{t\in I}\min_i F_i^y(t)/M_i .
\end{equation}
The targets are $-y_i(t)$. Throughout, $M_i$ is computed
without the added functions. We use a supremum to allow
discontinuous targets. These suprema are continuous in
the phases by the uniform bound on changes of a finite
sum. The choice $y=0$ gives \eqref{eq:common}. Uniformity
in the targets means that the same probability bound holds
for each fixed choice. A target chosen after observing the
phases could cancel an entire row.

\begin{thm}\label{th:main}
For $k\ge2$, $K\ge1$ and $0<r<1$, take the supremum over
\eqref{eq:rows} and all $G,I$ as above with $K_I\le K$. Then
\begin{equation}\label{eq:worst}
      \sup \PP\{R_I\le r\}
           \asymp_k \min\{1,r+r^2\log(2K)\}.
\end{equation}
The lower bound holds with an absolute constant, with scalar
coefficients identical in all rows. For $K\ge2$ it holds even
with $G=\R$, $I$ a finite union of closed intervals of equal
length, and just the rows $|D_N(2t)|,|D_N(3t)|$ from
\eqref{eq:prime}, repeated if necessary.
More explicitly, put $m_i=\EE F_i(0)$ and let $l$ be
the number of rows with $M_i<A m_i$ for a sufficiently
large absolute constant $A$. For each system with $k\ge2$,
\begin{align}
 \PP\{R_I\le r\}
   &\le C\big(lr+
       (k^6\log(2k)+k^3\log(2K_I))r^2\big),\label{eq:quad}\\
 \PP\{R_I\le r\}
   &\le C\big(k^{7/2}\sqrt{\log(2k)}\,r+
                             k^3 r^2\log(2K_I)\big).\label{eq:explicit}
\end{align}
Here $C$ is absolute. For $k=1$ the supremum has order $r$
for every $K$. All upper bounds hold also for $R_I^y$
uniformly in the targets.
\end{thm}

The constants in \eqref{eq:worst} are independent of
$N$, the group, the coefficients, the characters and the spaces.
We do not know the best dependence on $k$.
For $0<\epsilon\le\epsilon_0$ with $\epsilon_0$ an absolute
constant sufficiently small, the supremum of the fractions
guaranteed with failure probability at most $\epsilon$ has order
\begin{equation}\label{eq:quantiles}
       \min\left\{\epsilon,
                   \sqrt{\frac{\epsilon}{\log(2K)}}\right\}
\end{equation}
up to constants depending on $k\ge2$. Indeed, setting both
terms in \eqref{eq:worst} at most a small multiple of
$\epsilon$ suffices, and the lower bound forces both restrictions.
The first regime can already occur with two summands.
The second comes from agreement of many phases at one time
and loss of that freedom for the other row.

\subsection{When all the maxima are large}

By \eqref{eq:quad}, the linear term disappears if every row
gains a sufficiently large factor from the freedom to move
in $I$. There is a further gain when every scalar projection
at one point is small in a high moment. For an integer
$q\ge2$ and complex linear functionals $\phi$ put
\begin{equation}\label{eq:weakmoment}
   W_i(q)=\sup_{\|\phi\|\le1}
      \left(\EE\left|\sum_j\phi(a_{ij})Z_j\right|^q\right)^{1/q}.
\end{equation}
In particular $W_i(2)^2$ is the largest second moment
of a scalar projection.
We also consider the system with the $Z_j$ replaced by
independent fair signs, common to all rows. Write
$M_i^\pm,R_I^\pm,W_i^\pm(q)$ for the resulting quantities,
using the sign means $M_i^\pm$ to normalize $R_I^\pm$.

\begin{thm}\label{th:high}
For each $k\ge1$ there are $c_k,\eta_k>0$ and $C_k\ge1$
with the following properties. Let $q\ge2$ be an integer
with $q\ge\log(2K_I)$.
\begin{enumerate}
\item If $W_i(q)\le\eta_k M_i$ for all $i$, then
\begin{equation}\label{eq:many}
   \PP\{R_I\le r\}\le (C_k r)^{c_k q}\qquad(r>0).
\end{equation}
\item If $W_i^\pm(q)\le\eta_k M_i^\pm$ for all $i$, then
\begin{equation}\label{eq:sign}
           \PP\{R_I^\pm\le c_k\}\le \e^{-q}.
\end{equation}
\end{enumerate}
These bounds hold also with the additions in
\eqref{eq:targetsums}, leaving all the parameters unchanged.
\end{thm}

For example, put
\begin{equation}\label{eq:dimension}
          d=\min_i\left(\frac{M_i}{W_i(2)}\right)^2.
\end{equation}
If $d\ge C_k\log(2K_I)$ one can use an exponent $c_k d$
in \eqref{eq:many}. With the sign version of $d$ the
corresponding bound in \eqref{eq:sign} is $\e^{-c_k d}$.
Indeed $W_i(q)\ll\sqrt q\,W_i(2)$ for either law, and
we may choose $q$ a sufficiently small multiple of $d$
rounded down. The dependence on $d$ in both exponents
is optimal in order. We will see this on $[0,1]$ with
two dilates of a sum over distinct primes.
For signs there is no uniform decay to zero as $r$
decreases, even when $n/8\le d\le2n$ for an arbitrarily
large fixed integer $n$ and the prime support may vary.

The weak moment condition can hold far beyond order $d$.
We give examples and explicit bounds in $k$ in
Section~\ref{sec:powers}. The step from one good fraction to
all small radii in \eqref{eq:many} works for families
of linear sums without a group of times. For this step
it is enough to know a positive lower bound for $\EE R_I$
and to impose the moment condition with a corresponding
constant. See Theorem~\ref{th:transfer}.

\subsection{From point values to means on moving intervals}

An application in which the vector coefficients are useful is
to choose a single translate for several local means.
For each $i$ take a finite set of primes $\pt_i$, coefficients
$b_{ip}\in\C$, a length $Y_i>0$, a real speed $d_i$ and an
exponent $1\le q_i\le\infty$. Consider
\[
  A_i(t)=\left\|\sum_{p\in\pt_i}
             b_{ip} f(p)p^{-\ii(d_i t+u)}
        \right\|_{L^{q_i}([0,Y_i],\,\dd u/Y_i)}.
\]
On any fixed compact interval $I$ of positive length,
with probability at least $1-\epsilon$, one can find a
$t\in I$ satisfying simultaneously
\begin{equation}\label{eq:localmeans}
       A_i(t)\ge c_k\epsilon\,\EE\max_{s\in I}A_i(s)
                          \qquad(1\le i\le k).
\end{equation}
In \eqref{eq:rows} take the union of the prime sets for the
columns, $a_{ip}(u)=b_{ip}p^{-\ii u}$ on $\pt_i$ and zero off it,
and $\chi_{ip}(t)=p^{-\ii d_i t}$. For the supremum norm one may
use continuous functions. This proves \eqref{eq:localmeans},
including the case of unequal speeds and lengths.
The result reduces a joint lower bound to separate mean maxima.
Estimating those means can still be an arithmetic problem.

\subsection{Sums over all integers}

Here is one consequence of allowing targets. Write
$S_X(t)=\sum_{n\le X} f(n)n^{-\ii t}$, with the same $f$
for both sums below. Take a closed interval $I$ of length $T$
and condition on \emph{all} values at primes at most $X/2$.
For fixed $0<\delta<1$, for $X,T$ sufficiently large with
$T\le\exp(X^{1-\delta})$, put
\[
  V=\sqrt{\frac X{\log X}\log(2+T)},\qquad
  U=\max_{t\in I}\min\{|S_X(2t)|,|S_X(3t)|\}.
\]
Then uniformly in the conditioning,
\begin{equation}\label{eq:fullintro}
       \PP\{U\le rV\mid (f(p))_{p\le X/2}\}
                    \le(C_\delta r)^{c_\delta\log(2+T)}
                       \qquad(r>0).
\end{equation}
For Rademacher values at the primes, the corresponding
conditional probability at $r=c'_\delta$ is at most
$(2+T)^{-c_\delta}$. This works both with complete
multiplicativity and with the convention $f(n)=0$ off
the squarefree integers. We will prove \eqref{eq:fullintro}
in Section~\ref{sec:lastprimes}. The terms left after
conditioning are precisely those at primes in $(X/2,X]$.
Everything else gives the targets in \eqref{eq:targetsums}.
Thus $V$ is a scale guaranteed by just the last band of
primes. Estimating the true size of $U$ for the full
multiplicative sum is a separate problem.

\section{Two sources of failure}\label{sec:dilates}

We prove the lower bound of Theorem~\ref{th:main} here.
The two examples may be chosen separately, since the larger
of two nonnegative numbers is at least half their sum.

\subsection{Two nearly opposite phases}

On any compact group take constant rows equal to
$|Z_1+Z_2|$, of mean $4/\pi$. The relative angle is uniform.
An angle at distance at most $r$ from $\pi$ gives
$|Z_1+Z_2|\le r$, an event of probability $r/\pi$.
For the real-line version take $N=2$ and a sufficiently short
interval about zero. By the deterministic bound on
$|D'_2|$, both dilates stay within $r/4$ of $D_2(0)$.
Using $|D_2(0)|\le r/2$ gives a lower bound of order $r$
since $M_i\ge4/\pi$. These examples suffice for bounded $K$.

For the dependence on $k$, take independent constant rows
$|Z_{2i-1}+Z_{2i}|$ on a compact group. Now the probability
of failure is at least
\[
              1-(1-r/\pi)^k\gg\min\{1,kr\}.
\]
Thus the coefficient of $r$ in \eqref{eq:quad} has the
right worst-case order when the vectors in different rows
may differ.

\subsection{A large maximum on each of two axes}

Let $H=(\Z/2\Z)^N$ and take
\[
  G=H\times H,\qquad
  I=(H\times\{0\})\cup(\{0\}\times H).
\]
The two rows are the moduli of
$\sum Z_j(-1)^{x_j}$ and $\sum Z_j(-1)^{y_j}$ at $(x,y)$.
For each row the maximum has expectation at least $2N/\pi$,
by choosing the signs to give positive real parts.
Yet
\begin{equation}\label{eq:axes}
    \max_{(x,y)\in I}\min\{F_1(x,y),F_2(x,y)\}
                        =\Big|\sum_{j=1}^N Z_j\Big|.
\end{equation}
One row is fixed at its value at the origin everywhere on
each axis, and the origin belongs to both. Here $I-I=G$,
so $K_I=2^{2N}/(2^{N+1}-1)$.
Thus $\log(2K_I)$ has the order of $N$.
The individual maxima and the common maximum are on the
scales $N$ and $\sqrt N$, respectively.

We will use a bound valid even for very small radii.
For all sufficiently large $N$ and all $u>0$,
\begin{equation}\label{eq:lowerCLT}
    \PP\left\{\Big|N^{-1/2}\sum_{j=1}^N Z_j\Big|\le u\right\}
                         \ge c\min(1,u^2).
\end{equation}
Indeed, the planar characteristic function $f_0$ of a
uniform phase satisfies
$|f_0(y)|\le(1+c_0|y|^2)^{-1/4}$, as proved in
Lemma~\ref{lem:char} below. Thus $f_0(y/\sqrt N)^N$
converges to $\exp(-|y|^2/4)$, using the covariance
$\tfrac12\operatorname{Id}_2$, and for $N\ge6$ its modulus
is at most $(1+c_0|y|^2/6)^{-6/4}$. This is integrable
on the plane. Fourier inversion gives uniform convergence
of the densities, hence a positive lower bound on the
unit disk. Taking $N=\lfloor\log_2 K\rfloor$ for large
$K$ and using \eqref{eq:axes} proves the required quadratic
lower bound on finite groups.

\subsection{The same obstruction at times $2t$ and $3t$}
\label{sub:dilates}

We can freeze a row with the square map and then reverse
the roles with the cube map. Write $\zeta=\e^{2\pi\ii/3}$.
Given $0<r<1$, put $\eta=r/100$. For each vector in
\begin{equation}\label{eq:targets}
             \{1,-1\}^N\ \cup\ \{1,\zeta\}^N
\end{equation}
choose a separate time at which the vector $(p_j^{-\ii t})_{j\le N}$
is within $\eta/2$ in each coordinate. Such times are
arbitrarily large. Indeed, any nontrivial character of $\T^N$
along this path is an exponential with nonzero frequency,
by unique factorization. Its long average is zero in the
limit. Approximation by trigonometric polynomials gives
equidistribution, and every open box has positive measure.

Around each time choose a closed interval of the same
positive length, small enough for them to be disjoint
and for the errors to be at most $\eta$ throughout.
The union $I$ has $m=2^{N+1}-1$ components.
Its difference set is covered by $m^2$ intervals of twice
the length, so $K_I\le2m$. The choice of $I$ is deterministic.

For unit complex numbers $z,w$ we have
$|z^d-w^d|\le d|z-w|$ for $d=2,3$.
On the first family of intervals, the squares are within
$2\eta$ of $1$ and the cubes approximate all the signs.
On the second, the cubes are within $3\eta$ of $1$ and
the squares approximate all the choices in $\{1,\zeta^2\}^N$.
For any two possible rotations $u,v$,
\[
    \EE\max\{\Real(uZ),\Real(vZ)\}
       =\tfrac12\EE|\Real((u-v)Z)|=|u-v|/\pi
\]
for $Z$ uniform on $\T$. Choosing the rotation separately
for each prime gives
\begin{equation}\label{eq:twomeans}
       M_1\ge N(\sqrt3/\pi-2\eta),\qquad
       M_2\ge N(2/\pi-3\eta).
\end{equation}
Both are at least $N/2$. At each $t\in I$, at least one
sum is within $3N\eta$ of $D_N(0)$. It follows that
\begin{equation}\label{eq:primeevent}
        |D_N(0)|\le rN/4\quad\Longrightarrow\quad R_I\le r .
\end{equation}
For $K$ sufficiently large choose $N=\lfloor\log_2 K\rfloor-2$.
Then $K_I\le K$, and \eqref{eq:lowerCLT} gives a probability
$\gg\min(1,r^2\log(2K))$ in \eqref{eq:primeevent}.
The construction uses no upper bound on the locations of
the intervals.

\subsection{A finite example with three primes}\label{sub:three}

For a numerical instance, take $N=3$, $r=1/25$, and
intervals of radius $10^{-4}$ centred at
$m\pi/(3\log 2)$ for the integers in Table~\ref{tab:prime}.
A bit equal to $1$ specifies the nontrivial root, in the
order $2,3,5$ of the primes. A zero bit specifies $1$.
The two zeros in the first column specify a single interval.

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}crrrrrrrr@{}}
\toprule
Root & 000 & 001 & 010 & 011 & 100 & 101 & 110 & 111\\
\midrule
$-1$ &0&4678464&3755292&8433756&3989307&8199741&7744599&4444449\\
$\zeta$ &0&5622504&8429460&5163066&8126032&5769922&7666594&5310484\\
\bottomrule
\end{tabular}
\caption{Centres for the two families of intervals, in units
of $\pi/(3\log 2)$.}\label{tab:prime}
\end{table}

Here are details for checking the instance. The $15$ distinct
integers have $175$ distinct ordered differences.
The step exceeds four radii, so $K_I=350/15=70/3$.
For each entry in row $d=2,3$ and each prime $p$ with bit
$b$, the bound to check is
\begin{equation}\label{eq:cert}
 \left|\exp\left(-\ii\frac{m\pi\log p}{3\log 2}
                      -\frac{2\pi\ii b}{d}\right)-1\right|
       +10^{-4}\log p < 1/300.
\end{equation}
Outward-rounded evaluations give upper bounds $0.002799$
and $0.003251$ for the left side over the two rows,
respectively. The second term in \eqref{eq:cert} pays for the
entire interval. Equations~\eqref{eq:twomeans} and
\eqref{eq:primeevent} still hold with $\eta=1/300=r/12$,
since $r/4+3\eta=r/2$. Thus $|D_3(0)|\le3/100$ suffices.
Relative to the phase at $2$, place the other two angles
within $3/200$ radians of the two nontrivial cube roots,
in either order. The sum of all three roots is zero, so
this gives the desired event with probability at least
$2(3/(200\pi))^2>45\cdot10^{-6}$. The proof for general $K$
is independent of this calculation.

\section{How to select a common time}\label{sec:context}

\subsection{The issue with individual estimates}

The classical theory of random Fourier series studies, among
other questions, boundedness and continuity of a random sum
as a function on a group. See, for example,
Ledoux and Talagrand \cite{LTfourier}.
For a single row on a whole compact group, Bednorz and
Lata{\l}a \cite[Theorem~8.1]{BedLat} answered a question
of Fernique for signs. Up to absolute constants its mean
maximum is the sum of its mean at the identity and the
largest mean maximum of a scalar projection by a functional
of norm at most one. This carries over to uniform phases by
the norm comparison in Lemma~\ref{lem:khin}.

In \eqref{eq:common} we can assume we know every individual
mean maximum. We then have to find a common point in several
random upper level sets. Even with independent copies in
the rows, estimating the mean measure of their intersection
can be wasteful. A row of characters on the sign cube can
have a maximum of order $N$, yet the expected fraction of
points giving any fixed positive proportion of $N$ is
exponentially small in $N$, by concentration at one point.

The maximum of a minimum also arises in the theory of
excursions. D\k{e}bicki, Hashorva, Ji and Tabi\'s
\cite[Theorem~1.1]{DHTJ} give an asymptotic formula for
the probability that independent stationary real Gaussian
processes simultaneously exceed a high level, under local
correlation conditions. There the interval is fixed and
the level tends to infinity. We ask how often a fraction
of the respective maxima is missed, allowing the processes
and the time set to vary.

In number theory, Heap and Li \cite[Theorem~1]{HeapLi}
give a lower bound for the maximum of the smaller modulus
of two $L$-functions on the critical line, including
primitive Dirichlet $L$-functions and the Riemann zeta
function.
Inoue and Li \cite[Theorem~1]{ILlarge} obtain simultaneous
large values of the real parts of rotated logarithms of
distinct primitive Dirichlet $L$-functions at one height in
$[T,2T]$, for fixed real part in $(1/2,1)$.
There the phases come from the height and the arithmetic
of the characters is essential. Here the input is a product
law of phases. Absolute values or norms allow us to treat
even coincident rows. The example in Section~\ref{sub:dilates}
uses no assertion about deterministic $L$-functions.

At a single point, negative moments control small values.
Favorov's theorem \cite[inequality~(13)]{FavK} includes
complex normed spaces with the circle acting by scalar
rotations. It compares the second moment norm with the
negative moment norm of order $-q$ for $0<q<1$.
This already applies to a single maximum by taking
continuous functions on $I$ with the supremum norm.
For the earlier scalar comparison of Gorin and Favorov
see \cite[p.~3]{RTW}. Rapaport, Tkocz and Wu
\cite[Theorem~1]{RTW} determine the sharp constants for
scalar Steinhaus sums in this range. Our transfer between systems of phases requires a
bound linear in the radius for translated sums under
nonuniform product laws, and a quadratic bound on a
different scale. We give both in Section~\ref{sec:circles}.

\subsection{The choice of order}

Start with independent copies of the rows. Suppose an
admissible set $S\subset I$ remains after some of them have
taken large values. A lower bound on $|S|$ alone might tell
us little about the next maximum on $S$. We compare two
ways of spending a given number of points on a single row.

\begin{enumerate}
\item Use the points directly. Choose a small list $A\subset I$
on which the mean maximum has already reached a prescribed
fraction of $M$.
\item Use the points as shifts. A random list $V$ of about
$|I-I|/|S|$ shifts has a good chance of covering any given
point of $A$ by $S+V$. No simultaneous covering of $A$ is
needed. It suffices to cover a maximizer independent of $V$.
\end{enumerate}

If the shifts themselves have small mean maximum, a
comparison on sumsets forces a large value on
$S\cap(A-V)$. To make this work in succession, at each
step we use the row requiring the fewest points in the
first test. A difficulty remains. The large values just
found might occupy so little of $S$ that at the next step
the list of shifts would be too expensive. We spread the
selected points over $S$, add noise on the circle and
lower the required height. This improves the exponent of
the measure bound and allows the process to continue.

Finally we need the \emph{same} phases in every row.
A random mixture of the independent copies, followed by
fresh draws on the circle, has exactly the prescribed law.
We shall control failure at the selected point under this
last randomization. The choices of $S$ and of the point
are allowed to depend on all the previous draws.

The comparison on sumsets is related to the vector
contraction principle of Maurer \cite[Theorem~3]{Maurer}.
We need one coefficient close to one. We give a coupling
proof in Section~\ref{sec:width} and sharpen it in
Section~\ref{sec:transport}. Readers concerned only with
fixed $k$ can use the first comparison and the unmodified
mixture of Section~\ref{sec:mix}. The two refinements in
Sections~\ref{sec:transport} and~\ref{sec:clipping} improve
only the explicit dependence on $k$. For the general
order \eqref{eq:worst} at fixed $k$, the simple mixture
alone suffices. Section~\ref{sec:envelope} makes it possible
to remove the linear term for rows with large maxima.

\subsection{From a common time to a bound at every radius}

An exponent given by a dimension as in \eqref{eq:dimension}
has a precedent in Gaussian small-ball inequalities.
For a centred Gaussian vector in a separable Banach space,
Lata{\l}a and Oleszkiewicz \cite[Theorem~4]{LatOle} bound
the probability of a norm at most $r$ times its median
$M$ by $\tfrac12(2r)^{M^2/(4\sigma^2)}$ for $0\le r\le1$,
where $\sigma$ is the largest standard deviation of a unit
scalar projection. For a two-sided description in terms
of the polar body see Mourtada \cite[Theorem~1.5]{MourtGauss}.
Here we have product measure on circles, and even the
homogeneous sublevel set for a maximum of minima can be
nonconvex.

For Theorem~\ref{th:high} we can leave Fourier analysis
once the time has been selected. A disk of possible biases
produces signs that work for several scalar projections
simultaneously. The convex distance inequality on the cube
then gives an exponentially small probability of failure.
To return to continuous phases, start anywhere on the
torus and rotate every coordinate by either $+\theta$ or
$-\theta$. The new sum is a sign sum times $\sin\theta$
plus a known vector. This is where uniformity in the
targets matters. The sign result bounds the probability
of entering a small sublevel set in one step. Reversing
the step lets us compare two sublevel sets and iterate.
Sections~\ref{sec:moments}--\ref{sec:arcs} give this
argument, which may be read independently of the selection
once \eqref{eq:conc} is available.

\section{Two scales for small values}\label{sec:projections}

What distinguishes a failure caused by two cancelling
summands from one caused by many small summands? We need
a measure of the size of a scalar projection after a
bounded number of large terms have been removed. The same
measure will determine which rows require a search for a
large value.

\subsection{Four terms in each projection}

Suppress the row index. Write $B^*$ for the closed dual
unit ball of the finite-dimensional span of the coefficients.
Whenever a functional from $B^*$ is applied to a target
outside this span, use a norm-preserving extension by
Hahn--Banach. The estimates will hold for each such
extension. Put
\begin{equation}\label{eq:weak}
 m=\EE F(0),\qquad
 v=\sup_{\phi\in B^*}\left(\sum_j|\phi(a_j)|^2\right)^{1/2}.
\end{equation}
Translation of all times leaves the law of one row unchanged,
since each phase acquires a fixed multiplier of modulus one.
In particular $\EE F(t)=m$ for every $t$.
Joint stationarity of different rows is unnecessary.
For a scalar projection with coefficient norm $b$ in $\ell^2$,
the second moment of its modulus is $b^2$ and the fourth
moment is at most $2b^4$, by expanding and matching phases.
Interpolation gives a first moment at least $b/\sqrt2$.
Consequently
\begin{equation}\label{eq:vm}
       \max_j\|a_j\|\le v\le\sqrt2\,m,\qquad m\le M.
\end{equation}

For each $\phi$ let $T_\phi$ consist of the indices of the
four largest $|\phi(a_j)|$, or all indices if $N<4$.
Break ties by index. Define
\begin{equation}\label{eq:trim}
  \sigma=\sup_{\phi\in B^*}
     \left(\sum_{j\notin T_\phi}|\phi(a_j)|^2\right)^{1/2}.
\end{equation}
The number four will leave five groups for planar Fourier
inversion. The deleted indices may be different for every
projection. To see that the remaining process is still a
row, take the coefficients
\[
     \wt a_j(\phi)=\phi(a_j)\one_{\{j\notin T_\phi\}}
                        \quad\text{in }\ell^\infty(B^*).
\]
This requires no continuity in $\phi$. The span of the
new coefficients is again finite dimensional. For the row
$\wt F$ with the original characters and these coefficients,
\begin{equation}\label{eq:trimrow}
       \wt v=\sigma,\qquad
       |F(t)-\wt F(t)|\le2v,\qquad
       |\wt M-M|\le2v,\qquad \wt m\le m+2v .
\end{equation}
In fact the quantity $v$ is the operator norm of
$(b_j)\mapsto\sum b_j a_j$ from $\ell^2$. Interchanging the
suprema over $\phi$ and over $\sum |b_j|^2\le1$ proves the
first identity. Cauchy--Schwarz on the deleted terms gives
the other assertions, with the pointwise estimate valid
for every realization.

\subsection{A bound with different thresholds}

Write $\LK=\sqrt{\log(2K_I)}$ and $\lgk=\sqrt{\log(2k)}$.
Restore the row index. A row with $M_i$ large compared with
$\sigma_i\LK$ can keep much of its individual scale even
when the set $I$ has large doubling.

\begin{thm}\label{th:fine}
There are absolute constants $B,C>0$ with the following
property. For $k\ge2$, put
\begin{equation}\label{eq:scales}
 s_i=\max\left\{\sigma_i,\
     \frac{(M_i-B(m_i+k\sigma_i\LK))_+}{k^{5/2}\lgk}\right\},
 \qquad Q_i=\max\{m_i,M_i-B k\sigma_i\LK\},
\end{equation}
where $(x)_+=\max(x,0)$. There is a joint law of product
Haar phases $Z$ and a point $t_*\in I$ such that for each
$i$ and $h>0$
\begin{equation}\label{eq:pointfine}
     \PP\{F_i^y(t_*)\le h\}
       \le C\min\{1,h/m_i,h^2/s_i^2\}.
\end{equation}
This is the same law of $(Z,t_*)$ for all bounded
deterministic $y_i$ and all thresholds. An entry with zero
denominator is omitted.
Consequently for arbitrary $h_i>0$,
\begin{align}
 \PP\big\{&\text{for every }t\in I
                  \text{ some }F_i^y(t)\le h_i\big\}\notag\\
    &\le C\sum_{i=1}^k
       \min\{1,h_i/m_i,h_i^2/s_i^2\}\notag\\
    &\le C'\sum_{i=1}^k
       \min\left\{1,\frac{k^{5/2}\lgk\,h_i}{Q_i},
                          \frac{h_i^2}{\sigma_i^2}\right\}.
                                                    \label{eq:fine}
\end{align}
\end{thm}

The law in \eqref{eq:pointfine} uses auxiliary randomness.
We will take $t_*$ in a countable subset of $I$, so values
of arbitrary deterministic functions at $t_*$ are measurable.
The event in \eqref{eq:fine} is measurable as well, since
it is the event that $\sup_{t\in I}\min_i F_i^y(t)/h_i\le1$,
with the supremum continuous in the phases.
If every point fails, $t_*$ fails, so a union bound gives
the first estimate in \eqref{eq:fine}. For the second use
\[
    Q_i\le(1+B)m_i+k^{5/2}\lgk\,s_i,\qquad
    \min(1,x^2)\le x\quad(x\ge0).
\]
This is why a minimum can be taken inside the sum.

Here is how the two estimates give
Theorem~\ref{th:main}. Take $h_i=rM_i$ and $A=2B$.
In \eqref{eq:pointfine} a row with $M_i<A m_i$ costs
$O(r)$. Of the remaining rows, those with
$M_i\ge4B k\sigma_i\LK$ have
$s_i\ge M_i/(4k^{5/2}\lgk)$, so each costs
$O(k^5\lgk^2 r^2)$. For all others use $s_i\ge\sigma_i$
to get $O(k^2\LK^2 r^2)$ per row. This gives
\eqref{eq:quad}. For \eqref{eq:explicit}, use the last
bound in \eqref{eq:fine}, taking $Q_i\ge M_i/2$ when
$M_i>2B k\sigma_i\LK$ and the quadratic term otherwise.

\section{Small values under a change of phase law}\label{sec:circles}

Let $\nu$ be normalized Haar measure on $\T$.
In the last step of the selection we use independent phases
$\xi_j$ with densities
\begin{equation}\label{eq:tilt}
        1+2\Real(\overline b_j z)
                    \quad\text{with respect to }\nu,
         \qquad |b_j|\le1/4 .
\end{equation}
Their means are $b_j$. We first prove an estimate which
also covers the slightly larger biases needed for the
noise in Section~\ref{sec:balance}.

\subsection{Concentration in the angles}

If the independent angles have densities bounded below by
$1/4$ relative to the uniform law, any real $A$-Lipschitz
function $Y$ of the angles for Euclidean distance satisfies
\begin{equation}\label{eq:conc}
 \EE\e^{\lambda(Y-\EE Y)}\le \e^{C\lambda^2 A^2},
 \qquad
 \PP\{|Y-\EE Y|>x\}\le 2\e^{-c x^2/A^2}\quad(x>0).
\end{equation}
For $A=0$ the probability is zero. Indeed apply the standard
normal distribution function to independent real standard
normals and then the angular quantile functions on $[0,2\pi]$.
The resulting function of the normals is $C_0 A$-Lipschitz,
as each angular quantile function is $8\pi$-Lipschitz.

For completeness, the rotation proof of Pisier's inequality
\cite{PisG}, in the form described by Bobkov and Volzone
\cite[Theorem~1.1 and proof]{BV} with Maurey's simplification,
goes as follows. Let $g,g'$ be independent standard Gaussian
vectors, and put $g_\theta=g\cos\theta+g'\sin\theta$.
For a smooth $D$-Lipschitz function $f$, Jensen's inequality
first in $g'$ and then in uniform $\theta\in[0,\pi/2]$ gives
\begin{align*}
 \EE\e^{\lambda(f(g)-\EE f(g))}
  &\le \EE\e^{\lambda(f(g)-f(g'))}\\
  &\le \frac2\pi\int_0^{\pi/2}
       \EE\exp\big(-\tfrac{\pi\lambda}{2}
         \langle\nabla f(g_\theta),g'_\theta\rangle\big)\dd\theta
   \le \e^{\pi^2\lambda^2 D^2/8}.
\end{align*}
Here $g'_\theta$ denotes the derivative in $\theta$.
At each fixed $\theta$ it is a standard normal vector
independent of $g_\theta$. Smoothing by convolution and
letting the smoothing radius tend to zero gives the same
bound for a Lipschitz function. Optimizing in $\lambda$
gives \eqref{eq:conc}. In particular $\Var Y\ll A^2$.

For any compact set of times $S$, the maximum of a row
over $S$ is $v$-Lipschitz in its angles. Indeed, differences
of the vector sums have norm at most $v$ times the
$\ell^2$ norm of the changes in the phases, by the operator
interpretation in \eqref{eq:trimrow}. The same argument
covers a fixed translate of a vector sum. We will also
use \eqref{eq:conc} for maxima and minima of several
functions with a common Lipschitz bound.

\subsection{Five groups for a density bound}

\begin{lem}\label{lem:char}
For a phase of density \eqref{eq:tilt}, its characteristic
function on $\R^2$, with $\C$ identified with $\R^2$, satisfies
\begin{equation}\label{eq:charenv}
       |f_b(y)|\le (1+c|y|^2)^{-1/4}
\end{equation}
with an absolute $c>0$.
\end{lem}

\begin{proof}
The variance of every unit projection is at least $1/4$,
as its second moment is $1/2$ and its mean has modulus
at most $1/4$. Taking an independent copy $\xi'$ and using
\[
  1-|f_b(y)|^2
     =\EE\big(1-\cos\langle y,\xi-\xi'\rangle\big)
\]
gives a lower bound $c_1|y|^2$ for $|y|\le1$.
On each fixed compact annulus about zero the modulus is
uniformly below one by compactness in $(b,y)$ and full
support on the circle.

For $R=|y|\ge2$, rotate the integral to have phase
$R\cos\theta$. Omit arcs of radius $R^{-1/2}$ about
$0$ and $\pi$ at a cost $O(R^{-1/2})$. The amplitude
and its first derivative are bounded. One integration by
parts on the complementary arcs gives a boundary term of
size $O(R^{-1/2})$ and a remaining integral bounded by
\[
  \frac C R\int_{R^{-1/2}}^{\pi/2}
        \left(\frac1{\sin\theta}
              +\frac1{\sin^2\theta}\right)\dd\theta
                   \ll R^{-1/2}.
\]
Combining the three ranges and decreasing $c$ proves
\eqref{eq:charenv}.
\end{proof}

\begin{lem}\label{lem:plane}
For the parameters of \eqref{eq:weak} and \eqref{eq:trim},
suppose $\sigma>0$. For independent phases as in \eqref{eq:tilt}
and every fixed vector $x$,
\begin{equation}\label{eq:plane}
      \PP\left\{\Big\|x+\sum_j a_j\xi_j\Big\|\le h\right\}
                          \ll h^2/\sigma^2
                       \qquad(h>0).
\end{equation}
\end{lem}

\begin{proof}
Choose $\phi\in B^*$ for which the remaining coefficient
norm in \eqref{eq:trim} is $s\ge\sigma/2$.
Order $d_j=|\phi(a_j)|$ decreasingly, so that
$\sum_{j>4}d_j^2=s^2$. We can make five disjoint groups
of indices, each with sum of squares at least $s^2/10$.
If $d_5^2\ge s^2/10$, use the first five singletons.
Otherwise start with the fifth index and stop each group
on reaching $s^2/10$. Each completed group uses less
than $s^2/5$, so there is enough mass for five.

A rotation or translation of the scalar sum does not
affect the resulting bound on the modulus of its
characteristic function. By independence and
Lemma~\ref{lem:char} this modulus is bounded by
\[
      \prod_j(1+c d_j^2|y|^2)^{-1/4}
             \le (1+c s^2|y|^2/10)^{-5/4}.
\]
The last function has integral $O(s^{-2})$ on the plane.
Hence the projection has a density bounded by $C/s^2$.
A ball of radius $h$ for the norm projects into a disk
of radius $h$, giving \eqref{eq:plane}.
\end{proof}

\subsection{A linear bound at the mean scale}

\begin{lem}\label{lem:linear}
Take independent phases as in \eqref{eq:tilt}. For
$X=x+\sum_j a_j\xi_j$ put $w=\EE\|X\|$ and
$m=\EE\|\sum_j a_j Z_j\|$ for uniform phases. Then
\begin{equation}\label{eq:mean-both}
       w\ge m/2,\qquad
       w\ge\Big\|x+\sum_j a_j b_j\Big\|.
\end{equation}
If $w>0$, then
\begin{equation}\label{eq:linear}
       \PP\{\|X\|\le h\}\ll h/w
                            \qquad(h>0)
\end{equation}
with an absolute constant.
\end{lem}

\begin{proof}
Each density is at least $1/2$. Use independent fair coins
to choose a uniform phase or a phase of the residual law
at every index. Conditional on the chosen indices and the
residual draws, the uniform part is symmetric. Its expected
norm cannot decrease on addition of a fixed vector, by
convexity. Represent the uniform part as a random subsum
of $\sum a_j Z_j$. Jensen's inequality in the coins now
gives $m/2$. The other inequality in \eqref{eq:mean-both}
is Jensen's inequality in the phases.

If $v=0$ then all coefficients vanish and $\|X\|=w$
deterministically. We may therefore suppose $v>0$ and
$0<h<w/2$. By \eqref{eq:conc}
the variance of $\|X\|$ is $O(v^2)$, so
\begin{equation}\label{eq:linear-var}
       \PP\{\|X\|\le h\}\ll v^2/w^2 .
\end{equation}
If $\sigma\ge v/2$, the geometric mean of this and
\eqref{eq:plane} gives \eqref{eq:linear}.

Suppose $\sigma<v/2$. In a projection attaining $v$,
some coefficient has modulus at least $v/4$, since
the largest four account for at least $3v^2/4$ in
squared norm. Call its index $\ell$.
Fixing all other phases, the probability of hitting a disk
of radius $h$ in this projection is $O(h/v)$ by arc length
and the density bound. Moreover, for a hit to be possible
one needs
\[
           \|X-a_\ell\xi_\ell\|\le h+v .
\]
This last condition involves only the other phases. Its
probability is $O(\min(1,v^2/w^2))$. Indeed, for $w\ge8v$
the reduced norm has mean at least $w-v$, variance $O(v^2)$
and the threshold is at least $w/4$ below the mean.
For $w<8v$ increase the absolute constant.
Multiplying the two bounds proves \eqref{eq:linear}.
\end{proof}

For $k=1$ take $X$ in $\ell^\infty(I,E)$ with coefficients
$t\mapsto a_j\chi_j(t)$ and $x=y$. The expectation of
the norm is at least $M/2$ by \eqref{eq:mean-both}, proving
the upper bound of Theorem~\ref{th:main} for a single row.

\section{The cost of shifting a set}\label{sec:width}

For a row with uniform phases and a compact set $S\subset G$,
write
\begin{equation}\label{eq:width}
         w(S)=\EE\max_{s\in S}F(s),\qquad w(\varnothing)=0 .
\end{equation}
We also set a maximum of the nonnegative row over an empty
set to zero. By stationarity $w(S+y)=w(S)$ and
$w(\{y\})=m$. This section and the next prove the following
comparison. The parameter $\eta$ lets the cost of the
second set appear with very little loss.

\begin{prop}\label{pr:width}
For compact nonempty $S,V$ and $0<\eta\le1$,
\begin{equation}\label{eq:widthmain}
       w(S+V)\le (1+\eta)w(V)+C\eta^{-1/2}w(S).
\end{equation}
Here $S+V=\{s+v:s\in S,\,v\in V\}$ and $C$ is absolute.
\end{prop}

We first obtain a version with $C/\eta$ in place of
$C/\sqrt\eta$. The two arguments agree except for one
coupling of three phases. The reader can use the first
version throughout if constants depending on $k$ are
sufficient.

\subsection{A comparison with prescribed probabilities}

On a finite state space $\mathcal X$ with a probability
$\mu$, let
\begin{equation}\label{eq:coupling}
       H_\mu(b)=\sup\EE\Real(Z b(X))
\end{equation}
for a complex function $b$. The supremum is over joint
laws with $X\sim\mu$ and $Z\sim\nu$. There is no independence
requirement between $Z$ and $X$. A maximizing law exists
by compactness. The following bounds explain why differences
of coefficients are the right quantities.
For independent $X,Y$ of law $\mu$,
\begin{equation}\label{eq:transportcost}
    \EE|b(X)-\mu(b)|\le\EE|b(X)-b(Y)|
                             \le\pi H_\mu(b).
\end{equation}
The first inequality is Jensen's. For the second draw $Z$
independently of the pair. Choose the member of the pair
giving the larger real part after multiplication by $Z$,
with a fair coin for ties. Each member has conditional
probability $1/2$ of being chosen given the pair. The mean
of the larger real part is $\EE|b(X)-b(Y)|/\pi$ by the
calculation in Section~\ref{sub:dilates}.

Let $a,u,v$ be functions of the state, with $|u|=|v|=1$.
Set $b_0=av$, $b_1=au$ and $b_2=a$. Then
\begin{equation}\label{eq:cost-three}
      H_\mu(auv)\le H_\mu(b_0)+\pi H_\mu(b_1)+\pi H_\mu(b_2).
\end{equation}
Indeed, fix a state $y$ and replace $u(X)$ by $u(y)$
in \eqref{eq:coupling}. The new supremum is $H_\mu(b_0)$,
since $u(y)$ is a constant rotation. The pointwise error
in the product is bounded by
\[
          |a(X)u(X)-a(y)u(y)|+|a(X)-a(y)|.
\]
Average in $y$ with law $\mu$ and use
\eqref{eq:transportcost}.

\subsection{From couplings to maxima}

Let $f$ be any real function on $\mathcal X$. We claim that
for independent uniform phases $Z_0,Z_1,Z_2$ and one
uniform phase $Z$,
\begin{align}
 &\EE\max_{x\in\mathcal X}
        \{f(x)+\Real(Z(auv)(x))\} \notag\\
 &\qquad\le\EE\max_{x\in\mathcal X}
   \{f(x)+\Real((1+\eta)Z_0 b_0(x)
                        +B Z_1 b_1(x)+B Z_2 b_2(x))\}.
                        \label{eq:replace}
\end{align}
For now take $B=2\pi(1+\eta)/\eta$.
Use for $\mu$ the distribution of a maximizer on the left,
with ties settled in a fixed order. The left side is at most
$\mu(f)+H_\mu(auv)$. To lower bound the right side, choose
an index in $\{0,1,2\}$ with probabilities
\[
           \frac1{1+\eta},\qquad
           \frac{\eta}{2(1+\eta)},\qquad
           \frac{\eta}{2(1+\eta)} .
\]
For index $\ell$ use an optimal coupling in $H_\mu(b_\ell)$
for $X,Z_\ell$ and draw the other two phases independently.
The phase triple has law $\nu^3$ and $X$ has law $\mu$.
Evaluating at this state gives the lower bound
$\mu(f)+H_\mu(b_0)+\pi H_\mu(b_1)+\pi H_\mu(b_2)$.
This proves \eqref{eq:replace} by \eqref{eq:cost-three}.

\subsection{Applying the comparison to Fourier sums}

Take a state $(\phi,s,t)\in B^*\times S\times V$ and use
\[
         a=\phi(a_j),\qquad u=\chi_j(s),\qquad v=\chi_j(t)
\]
for the $j$th term. First use finite subsets in all three
coordinates. Conditional on all other phases, their
contribution to the real part is the function $f$ in
\eqref{eq:replace}. Replace the terms successively, with
fresh independent triples for each index. Separate the
three resulting maxima. Passing to increasing finite dense
sets gives
\begin{equation}\label{eq:cost-upgrade}
             w(S+V)\le(1+\eta)w(V)+B(w(S)+m).
\end{equation}
Indeed, the norm is the supremum of real parts over $B^*$,
and character multiplication gives the term at $s+t$.
Compactness, continuity and the bound $\sum_j\|a_j\|$
justify the limit. Since $m\le w(S)$, the elementary
comparison follows. It remains to reduce $B$ to
$O(\eta^{-1/2})$.

\section{Moving an angle at quadratic cost}\label{sec:transport}

The preceding choice of an index spends probability mass
on the two smaller terms in \eqref{eq:replace}.
To keep a larger share of the first term we instead move
its angle by a small amount. The first-order change will
average to zero.

\begin{lem}\label{lem:transport}
In \eqref{eq:replace} one can take $B=C/\sqrt\eta$ with
an absolute constant.
\end{lem}

\begin{proof}
Fix $\mu$ as in the proof of \eqref{eq:replace}. Start with
a coupling $(X,Z)$ attaining $H_\mu(b_0)$ and write
$Z=\e^{\ii\theta}$ with $0\le\theta<2\pi$.
For $\ell=1,2$ choose a function $g_\ell$ on the states
with
\[
       \mu(g_\ell)=0,\qquad |g_\ell|\le1,\qquad
       \EE\Real(g_\ell(X)b_\ell(X))=H_\mu(b_\ell).
\]
The conditional means of the phases in optimal couplings
for $b_\ell$ have these properties.
For $0<\epsilon\le1/8$, conditional on $(X,\theta)$ draw
$z=(Z_1,Z_2)$ with density $1+\epsilon H(X,z)$ relative
to $\nu^2$, where
\[
          H(X,z)=2\Real\big(\overline z_1g_1(X)
                               +\overline z_2g_2(X)\big).
\]
The unconditional pair has law $\nu^2$ by centring, and
$\EE\Real(Z_\ell b_\ell(X))=\epsilon H_\mu(b_\ell)$.

Set
\[
       H_0(u,z)=\EE(H(X,z)\mid\theta=u),\qquad
       A(\theta,z)=\int_0^\theta H_0(u,z)\dd u
\]
using the original coupling for the conditional probabilities
of the finitely many states. Conditional on $z$, the density
of $\theta$ relative to the uniform angle is
$1+\epsilon H_0(\theta,z)$. Its distribution function
multiplied by $2\pi$ is $\theta+\epsilon A(\theta,z)$.
Consequently
\[
        Z_0=\exp(\ii\theta+\ii\epsilon A(\theta,z))
\]
is uniform independently of the pair $z$.

We have $|A|\le8\pi$ and
$\int A(\theta,z)\dd\nu^2(z)=0$ at each $\theta$.
Expanding the exponential in $Z_0-Z$ and integrating against
$1+\epsilon H(X,z)$ therefore gives
\[
           |\EE(Z_0-Z\mid X,\theta)|\le C_1\epsilon^2.
\]
Both $Z_0$ and $Z$ are uniform. Subtracting $\mu(b_0)$
and using \eqref{eq:transportcost} now gives the relative
bound
\[
    \big|\EE((Z_0-Z)b_0(X))\big|
      \le C_1\epsilon^2\EE|b_0(X)-\mu(b_0)|
      \le C_2\epsilon^2 H_\mu(b_0).
\]
Choose $\epsilon=c\sqrt\eta$ with $c$ so small that
$(1+\eta)(1-C_2\epsilon^2)\ge1$. With $B=\pi/\epsilon$
the expected value of the right-hand expression in
\eqref{eq:replace} at $X$ is at least the upper bound
from \eqref{eq:cost-three} plus $\mu(f)$. This proves the
lemma.
\end{proof}

Substitution into \eqref{eq:cost-upgrade} proves
Proposition~\ref{pr:width}.

\section{Lists of differences}\label{sec:differences}

To select a point in $S\subset I$, we will shift $S$ by
samples from $I-I$. The benchmark for the cost of a list
is measured on $I$ itself. We first record the volume
estimate that permits this change of set. In this section
write $L=|I|$ and $K=K_I$.

\begin{lem}\label{lem:triple}
Every nonempty finite $V\subset I-I$ satisfies
\[
                        |V-I|\le K^3 L .
\]
\end{lem}

\begin{proof}
We give a version of the minimal growth argument of Petridis
\cite[Proposition~2.1]{Petr} in which the list of shifts is
finite. For compact abelian groups the conclusion also
follows from the Pl\"unnecke--Ruzsa theorem of Candela,
Gonz\'alez-S\'anchez and de Roton
\cite[Theorem~1.3]{CanGR}, with the sets $I,-I$.

Write $V\subset P-Q$ for finite $P,Q\subset I$. Let $\gamma$
be the infimum of $|Z-I|/|Z|$ over compact $Z\subset I$ of
positive measure. Thus $\gamma\le K$. Choose such a $Z$
with ratio at most $\gamma+\delta$, for $\delta>0$. We claim
\begin{equation}\label{eq:petr}
       |Z-I-Q|\le \gamma |Z-Q|+\#Q\,\delta|Z|.
\end{equation}
Indeed, add the translates $Z-q$ one by one. Let $Z'\subset Z$
consist of the points already covered after shifting by $-q$.
It is compact. The increase in the measure of the union of
the corresponding $Z-I-q$ is at most
\[
      |Z-I|-|Z'-I|
         \le\gamma(|Z|-|Z'|)+\delta |Z|.
\]
This also holds when $|Z'|=0$. Since $|Z|-|Z'|$ is the
increase for the union of $Z-q$, summation gives
\eqref{eq:petr}.

At each point of $P-Q-I$, the convolution of the indicators
of $P-Z$ and $Z-I-Q$ is at least $|Z|$, by a single
representation of the point. Integration gives Ruzsa's
triangle inequality in the form
\[
   |V-I|\le\frac{|P-Z|\,|Z-I-Q|}{|Z|}
       \le K L(\gamma+\delta)(\gamma+\#Q\,\delta).
\]
Here $|P-Z|$ and $|Z-Q|$ are at most $|Z-I|\le K L$,
and we used $|Z-I|\le(\gamma+\delta)|Z|$ for the
second factor. Let $\delta$ decrease to zero.
\end{proof}

\begin{lem}\label{lem:lists}
Let $d\ge2$ be an integer. Suppose $w(A)\le uM$ whenever
$A\subset I$ and $\#A<d$. For any nonempty list $V$ of
$R$ points of $I-I$,
\begin{equation}\label{eq:lists}
       w(V)\le uM+C v\sqrt{\log\big(2K(1+R/d)\big)} .
\end{equation}
On an arbitrary list $V$ of $R\ge1$ points of $G$ one has
\begin{equation}\label{eq:singleton}
        w(V)\le m+C v\sqrt{\log R}.
\end{equation}
\end{lem}

\begin{proof}
For a sublist $P$ of $V$ of size between $1$ and $d-1$,
draw $z$ uniformly from $P-I$, independently of the row.
Each point of $P$ belongs to $z+I$ with probability
$L/|P-I|\ge K^{-3}$ by Lemma~\ref{lem:triple}.
In particular this holds conditionally for a maximizer on
$P$. For each fixed $z$, the section $P\cap(z+I)$ has
mean maximum at most $uM$ by translation. Hence for $x>0$,
\[
     \PP\{\max_P F>uM+x\}
        \le K^3\sup_z\PP\{\max_{P\cap(z+I)}F>uM+x\}
        \le 2 K^3 \e^{-c x^2/v^2}
\]
by \eqref{eq:conc}. Split $V$ into at most $1+2R/d$
such lists, use a union bound and integrate the tail capped
at one. This proves \eqref{eq:lists}. For
\eqref{eq:singleton}, use \eqref{eq:conc} directly at the
individual points, with equality $w(V)=m$ when $R=1$.
\end{proof}

The coefficient of $uM$ in \eqref{eq:lists} is exactly one.
This will allow consecutive target fractions of the mean
maximum to differ by only $1/(3k)$.

\section{Increasing the measure of the choices}\label{sec:balance}

Suppose that a high value is available on a fraction at
least $D^{-1}$ of a set. The following lemma can increase
that fraction to a multiple of $D^{-1/n}$ if we lower the
height by a factor of order $\sqrt n$. The hypothesis must
be available in every fixed subset of measure at least
one half. This allows us to spread out the choices before
adding noise.

\begin{lem}\label{lem:gain}
Let $(S,\mu)$ be a probability space and let
\[
       F(z,s)=\Big\|\sum_{j=1}^N z_j a_j(s)\Big\|
\]
be jointly measurable on $\T^N\times S$. Suppose the weak
norm \eqref{eq:weak} of the coefficients at every $s$ is
at most $v$. Use product Haar probability for $z$.
Let $D\ge1$, $h>0$ and $0<\alpha<1/10$.
Suppose for every measurable $U\subset S$ with
$\mu(U)\ge1/2$,
\begin{equation}\label{eq:balancein}
  \PP_z\{\mu\{s\in U:F(z,s)\ge h\}\ge D^{-1}\}\ge1-\alpha.
\end{equation}
For an integer $n\ge2$ put $\rho=1/(2\sqrt n)$.
If $\rho h\ge C v\sqrt{\log(2/\alpha)}$ for a sufficiently
large absolute $C$, then
\begin{equation}\label{eq:balanceout}
  \PP_z\left\{\mu\{s:F(z,s)\ge\rho h/2\}
                  \ge \frac{\alpha}{36} D^{-1/n}\right\}
       \ge1-5\alpha.
\end{equation}
\end{lem}

\subsection{Controlling both marginals}

We first construct a measurable $f(z,s)$ between zero and $D$,
supported on $F(z,s)\ge h$, such that
\begin{align}
    &\int_S f(z,s)\dd\mu(s)\le1,\qquad
              \EE_z f(z,s)\le3,                       \label{eq:both}\\
    &\EE_z\int_S f(z,s)\dd\mu(s)\ge1-\alpha.           \label{eq:mass}
\end{align}
Simply normalizing the indicator of the large values for
each good $z$ would give the first bound in \eqref{eq:both}.
The other bound prevents the chosen points from concentrating
in a small fixed part of $S$.

Start with zero and take $J=\lceil D\rceil$ steps.
At each step let $U$ be the deterministic set where the
current $\EE_z f(z,s)$ is at most two. It has measure at least
$1/2$ since the total mass is at most one.
For a $z$ satisfying the test in \eqref{eq:balancein}, add
to $f(z,\cdot)$ the density of normalized measure on
$\{s\in U:F(z,s)\ge h\}$ divided by $J$. For all other
$z$ add zero. Each increment is at most $D/J\le1$
pointwise and contributes at most $1/J$ to the integral
at fixed $z$. The second marginal can exceed two only
by the last increment that reaches the point. Thus it stays
at most three. Each step adds total mass at least
$(1-\alpha)/J$. This gives all the claims.

\subsection{A noise operator on the circle}

Let $T_\rho$ be the product convolution operator whose
one-coordinate probability density is $1+2\rho\Real z$.
It is self-adjoint. We need the hypercontractive inequality
\begin{equation}\label{eq:hyper}
          \|T_\rho f\|_2\le\|f\|_p,\qquad
                 p=2n/(2n-1),
\end{equation}
for real functions. Here and below the norms in the phase
variables use product Haar measure.
This is a special case of Bonami's theorem on the product
of first-harmonic multipliers on the torus
\cite[Chapter~III, Theorem~4, p.~385]{BonRiesz}.
Her criterion for the dual estimate is
$(2n-1)\rho^2\le1$. We give an elementary proof for
the smaller $\rho$ used here.

By duality it suffices to bound $T_\rho$ from $L^2$
to $L^{2n}$ with norm one. In one coordinate
$T_\rho g=a+\rho Y$, where $a=\int g\dd\nu$ and $Y$ is
the projection onto the first real harmonic.
Its law is symmetric and
$|Y|\le\sqrt{2(\|g\|_2^2-a^2)}$ by the sine and cosine
expansion. For real $a,b$,
\begin{equation}\label{eq:even}
    \frac{(a+b)^{2n}+(a-b)^{2n}}2
                         \le (a^2+2nb^2)^n.
\end{equation}
Indeed, the ratio of $\binom{2n}{2j}$ to $\binom n j$ is
$\prod_{\ell=0}^{j-1}(2n-2\ell-1)/(2j-2\ell-1)$,
at most $(2n)^j$. Use \eqref{eq:even} with $b=\rho Y$
and $4n\rho^2=1$. This proves the single-coordinate bound.
The product assertion follows by applying the bounds
one coordinate at a time and using Minkowski's inequality
in the direction
\[
  \big\|\,\|g\|_{2,x}\,\big\|_{2n,y}
          \le\big\|\,\|g\|_{2n,y}\,\big\|_{2,x}.
\]

\subsection{Transferring mass to a larger set}

\begin{proof}[Completion of the proof of Lemma~\ref{lem:gain}]
Draw $z'$ from $z$ using $T_\rho$. Both have the same
product law. Conditional on $z$, the new coordinates are
independent, of means $\rho z_j$, with densities at least
$1-1/\sqrt2>1/4$. If $F(z,s)\ge h$, the conditional mean
of $F(z',s)$ is at least $\rho h$ by Jensen's inequality.
Thus, by \eqref{eq:conc} and the hypothesis on $\rho h$,
\[
             \PP\{F(z',s)<\rho h/2\mid z\}\le\alpha
                      \qquad\text{when }F(z,s)\ge h .
\]
Let $g(z',s)=T_\rho f(\cdot,s)(z')$ and
$A(z')=\{s:F(z',s)\ge\rho h/2\}$. By symmetry of the
kernel, $g$ is the conditional mean of $f(z,s)$ given
$z'$. Equations~\eqref{eq:both} and~\eqref{eq:mass} give
\begin{equation}\label{eq:massgain}
      \int_S g(z',s)\dd\mu(s)\le1,\qquad
      \EE_{z'}\int_{A(z')} g(z',s)\dd\mu(s)\ge1-2\alpha .
\end{equation}
The other marginal in \eqref{eq:both} and $f\le D$ give
$\EE_z f(z,s)^p\le 3D^{p-1}$ at each $s$.
Consequently \eqref{eq:hyper} yields
\[
       \EE_{z'}\int_S g(z',s)^2\dd\mu(s)
                  \le(3D^{p-1})^{2/p}\le9D^{1/n}.
\]
Except with probability $4\alpha$, the integral over $A(z')$
in \eqref{eq:massgain} is at least $1/2$. Except with
probability $\alpha$, the integral of $g^2$ over $S$ is
at most $9D^{1/n}/\alpha$. Cauchy--Schwarz on $A(z')$
then gives \eqref{eq:balanceout} for $z'$, which has the
required law.
\end{proof}

\section{Selecting a time for independent rows}\label{sec:independent}

In this section each row has its own independent family
of uniform phases. The marginal quantities $m_i,v_i,M_i$
are unchanged. Retain $L=|I|$, $K=K_I$ and
$\LK=\sqrt{\log(2K)}$, $\lgk=\sqrt{\log(2k)}$.

\begin{prop}\label{pr:independent}
Let $k\ge2$ and take at most $k$ independent nonzero rows.
Suppose each satisfies
\begin{equation}\label{eq:indhyp}
       M_i\ge C_0\big(m_i+k v_i\LK+k^2 v_i\lgk\big)
\end{equation}
with a sufficiently large absolute $C_0$.
With probability at least $19/20$ there is a $t\in I$ with
\begin{equation}\label{eq:indcon}
       F_i(t)\ge \beta M_i/k^2\qquad\text{for every row},
\end{equation}
where $\beta>0$ is absolute.
\end{prop}

\subsection{Which row should go first?}

For $0<u<1$, set
\[
       d_i(u)=\min\{\#A:A\subset I\text{ finite},
                                      \ w_i(A)\ge uM_i\}.
\]
It is finite by approximation on a countable dense subset
of $I$, and nondecreasing in $u$. For $u\ge1/3$,
\eqref{eq:singleton} and \eqref{eq:indhyp} imply
\begin{equation}\label{eq:largelist}
       \log d_i(u)\ge c (M_i/v_i)^2
           \ge c C_0^2 k^4\log(2k).
\end{equation}
In particular all lists realizing these thresholds
contain at least two points.

For steps $1\le j\le k$ put
\[
      u_j=\frac13+\frac j{3k},\qquad
      u_0=\frac13,\qquad \alpha=\frac1{100k}.
\]
At step $j$, among rows still to be treated choose one
minimizing $d_i(u_j)$. Write $d$ for this minimum and $D$
for the preceding minimum, taking $D=1$ at the first step.
The order, with deterministic tie breaking, is independent
of the phases. We have $D\le d$. If $j>1$, then for the
current row
\begin{equation}\label{eq:previous}
        w_i(A)<u_{j-1}M_i
       \quad\text{for every }A\subset I\text{ with }\#A<D.
\end{equation}

The induction maintains a compact set $S\subset I$ on
which the preceding rows meet \eqref{eq:indcon}, with
\begin{equation}\label{eq:invariant}
        |S|\ge L D^{-(j-1)/(2k)} .
\end{equation}
Initially $S=I$. Condition on the preceding rows, so $S$
is fixed for the current one. We show that except with
conditional probability at most $5\alpha$ we can impose
the new constraint and keep measure at least
$L d^{-j/(2k)}$. Below we suppress the index $i$.

\subsection{Covering a maximizer}

Fix \emph{any} Borel subset $U\subset S$ with
$|U|\ge|S|/2$. Choose $A\subset I$ of size $d$ with
$w(A)\ge u_j M$. Draw
\begin{equation}\label{eq:countshifts}
    R=\left\lceil C_1 K L\log(2k)/|S|\right\rceil
\end{equation}
independent uniform points of $I-I$ as a list $V$ independent
of the phases. Since $x-U\subset I-I$ for $x\in A$,
\[
     \PP_V\{x\notin U+V\}
       =\left(1-\frac{|U|}{KL}\right)^R
       \le (1000k)^{-4}
\]
for $C_1$ sufficiently large, fixed from now on.
Put $S'=U\cap(A-V)$. This is finite even if $U$ is
only Borel. Each point of $A\cap(U+V)$ belongs to $S'+V$.
The nonnegative loss
\[
             w(A)-w(A\cap(U+V))
\]
has expectation in $V$ at most $(1000k)^{-4}M$.
Indeed, for each realization of the row use a maximizer
over the fixed finite set $A$. On a hit there is no loss,
and on a miss we lose at most the maximum on $A$.
Markov's inequality gives
\begin{equation}\label{eq:payoff}
         w(S'+V)\ge (u_j-1/(100k))M
\end{equation}
except with probability at most $\alpha/4$ in $V$.
No factor $d$ has been spent to obtain this estimate.

\subsection{Paying for the shifts}

By \eqref{eq:invariant},
$R\le C_2 K D^{1/2}\log(2k)$.
For $j>1$ use \eqref{eq:previous} and Lemma~\ref{lem:lists}
with $D$ in place of its parameter $d$. This gives
\begin{align}
    w(V)&\le u_{j-1}M+
              C v\sqrt{\log(2K(1+R/D))}\notag\\
        &\le u_{j-1}M+C_3 v(\LK+\lgk)
         \le (u_{j-1}+1/(100k))M .                    \label{eq:smallV}
\end{align}
The last step uses \eqref{eq:indhyp} with $C_0$ sufficiently
large. At $j=1$, use the second bound of Lemma~\ref{lem:lists}
on the $R\ll K\log(2k)$ singletons and $m\le M/C_0$.
This gives the same final bound.

On \eqref{eq:payoff}, $S'$ is nonempty.
Subtract $(1+\eta)w(V)$, with $\eta=1/(100k)$, from
\eqref{eq:payoff}. The difference is at least $M/(4k)$,
since $u_j-u_{j-1}=1/(3k)$. Proposition~\ref{pr:width}
therefore gives
\begin{equation}\label{eq:short}
                 w(S')\ge c_4 M/k^{3/2}.
\end{equation}
This is the point at which both near-unit coefficients
matter. The cost from $V$ has been compared with one
target fraction and the gain on $S'+V$ with the next.

\subsection{From one hit to the measure required for the next row}

Put $h=c_4 M/(2k^{3/2})$. By \eqref{eq:conc},
\eqref{eq:short} and \eqref{eq:indhyp}, conditional on
each good list $V$ the maximum on $S'$ reaches $h$ except
with probability at most $\alpha/4$. Thus the probability
in the row and $V$ together is at least $1-\alpha/2$.
Now fix the row first and let $H=\{t\in U:F(t)\ge h\}$.
A hit requires $x-v\in H$ for some $x\in A$, $v\in V$.
A union bound over the $dR$ candidates gives
\[
         \PP_V\{S'\cap H\ne\varnothing\}
                 \le d R |H|/(K L).
\]
If $|H|/|S|<1/(C_5 d\log(2k))$ with $C_5$ sufficiently
large, this last bound is at most $1/2$ by
\eqref{eq:countshifts}. Hence
\[
   \PP\left\{\frac{|H|}{|S|}\ge\frac1{C_5 d\log(2k)}\right\}
                              \ge 1-\alpha .
\]
This holds for every fixed $U$ of the required measure.

Apply Lemma~\ref{lem:gain} on $S$ with normalized Haar
restriction, $n=8k$ and $C_5d\log(2k)$ for its parameter
$D$. Here $\rho h\gg M/k^2$, so the noise hypothesis follows
from \eqref{eq:indhyp}. With probability at least $1-5\alpha$
the set of points in $S$ with $F\ge\beta M/k^2$ has relative
measure at least
\begin{equation}\label{eq:indgain}
       \frac{\alpha}{36}(C_5d\log(2k))^{-1/(8k)}
                         \ge d^{-1/(2k)} .
\end{equation}
For the last inequality it is enough that
$3\log d\ge8k\log(36/\alpha)+\log(C_5\log(2k))$,
which follows from \eqref{eq:largelist}.
The number $\beta>0$ is an absolute constant.

The new set is compact. Multiplying \eqref{eq:indgain}
by \eqref{eq:invariant} and using $D\le d$ completes the
induction. All sets passed on to the next step are given
by the previous row inequalities on $I$. Their measures
are measurable by Fubini. The auxiliary construction of
Lemma~\ref{lem:gain} is used only for a fixed given $S$,
so no joint selection of its densities over all possible
histories is required. A union bound over the steps costs
at most $5k\alpha=1/20$. This proves
Proposition~\ref{pr:independent}.

\begin{rem}\label{rem:fixedk}
With the elementary comparison of Section~\ref{sec:width},
\eqref{eq:short} becomes $w(S')\gg M/k^2$. Taking
$k^{5/2}v_i\lgk$ in place of $k^2v_i\lgk$ in
\eqref{eq:indhyp} then gives a common level
$\beta M_i/k^{5/2}$. The measure induction is unchanged.
\end{rem}

\section{From independent rows to common phases}\label{sec:mix}

The independent copies supply a time. We shall use this
time even on the exceptional outcomes of
Proposition~\ref{pr:independent}. This requires a bound on
how far the copies can fall short of their assigned levels.

\subsection{A single random error in the units of each row}

Draw an array $(Z_{ij})$ of independent uniform phases.
Write $F_i^{\ind}$ for row $i$ evaluated with its own
$Z_{ij}$, and $\wt F_i^{\ind}$ for its modification in
\eqref{eq:trimrow} with the same row of the array.
Let $\sg$ be the set of indices satisfying
\begin{equation}\label{eq:large}
  M_i\ge B\big(m_i+k\sigma_i\LK+k^2\sigma_i\lgk\big)
\end{equation}
with $B$ an absolute constant large enough for the following
argument. By \eqref{eq:vm} and \eqref{eq:trimrow}, for
$i\in\sg$ one has $\wt M_i\ge M_i/2$, $\wt m_i\ll m_i$
and $\wt v_i=\sigma_i$. Hence \eqref{eq:indhyp} holds
for these modified rows. In particular $\sigma_i>0$
there, since $\wt M_i>0$.

If $\sg$ is nonempty, put
\begin{equation}\label{eq:defect}
   D_*=\left(\min_{t\in I}\max_{i\in\sg}
       \frac{\beta\wt M_i/k^2-\wt F_i^{\ind}(t)}
            {\sigma_i}\right)_+ .
\end{equation}
The normalization makes $D_*$ a $1$-Lipschitz function
of the entire array of angles. Thus $\Var D_*\ll1$.
Since $\PP\{D_*=0\}\ge19/20$ by
Proposition~\ref{pr:independent}, we get
\begin{equation}\label{eq:ED}
                   \EE(1+D_*)^2\ll1
\end{equation}
by bounding the variance below by the contribution on
$D_*=0$.

Choose $t_*$ as the first point in a fixed countable dense
sequence of $I$ at which the maximum in \eqref{eq:defect}
is less than $1+D_*$. This is measurable by continuity.
If $\sg$ is empty, put $D_*=0$ and take any fixed
$t_*\in I$. Write $P_i=F_i^{\ind}(t_*)$ and
$\wt P_i=\wt F_i^{\ind}(t_*)$. By construction,
\begin{equation}\label{eq:seltrim}
  \wt P_i\ge c M_i/k^2-(1+D_*)\sigma_i
                              \qquad(i\in\sg).
\end{equation}
Switching back from the modified rows yields
\begin{equation}\label{eq:selected}
      P_i\ge c M_i/k^2-C(1+D_*)m_i
                       \qquad(i\in\sg),
\end{equation}
where we used $\sigma_i\le v_i\le\sqrt2\,m_i$.
For the remaining rows the quantity $Q_i$ from
Theorem~\ref{th:fine}, with the same $B$ as
in \eqref{eq:large}, satisfies
\begin{equation}\label{eq:small}
             Q_i\ll k^2\lgk\,m_i,\qquad s_i\ll\sigma_i
                     \qquad(i\notin\sg).
\end{equation}

\subsection{How to obtain exactly the desired law}

We shall use auxiliary random variables independent of the
array. Suppose that, given those variables, the complex
numbers $b_j$ are independent and centred, each of modulus
at most $1/4$. They can be functions of the array and the
auxiliary variables. Conditional on both, draw independent
$\xi_j$ with densities \eqref{eq:tilt}. Given the auxiliary
variables alone, the joint density relative to $\nu^N$ is
\[
     \EE_{\rm array}\prod_j(1+2\Real(\overline b_j z_j))=1 .
\]
Thus the resulting phases have product Haar law.
This identity uses the entire array law, including the
outcomes on which a prescribed level was missed.

With the array and auxiliary variables fixed define
\begin{equation}\label{eq:conditional}
       W_i^*=\EE_\xi\Big\|y_i(t_*)+\sum_j a_{ij}\chi_{ij}(t_*)\xi_j\Big\|.
\end{equation}
Lemmas~\ref{lem:plane} and~\ref{lem:linear} show that
the probability of failure in row $i$ at $t_*$ is at most
\begin{equation}\label{eq:rowfail}
       C\min\{1,h_i\EE(1/W_i^*), h_i^2/\sigma_i^2\}
\end{equation}
after integration over the other variables, again omitting
the last term if $\sigma_i=0$. Indeed, the fixed characters
do not change $m_i$ or $\sigma_i$.
By \eqref{eq:mean-both},
\begin{equation}\label{eq:condlow}
       W_i^*\ge m_i/2,\qquad
       W_i^*\ge\Big\|y_i(t_*)+\sum_j a_{ij}\chi_{ij}(t_*) b_j\Big\|.
\end{equation}
This settles \eqref{eq:pointfine} for rows outside $\sg$
by \eqref{eq:small}, whatever admissible mixture we use.
The second inequality is useful for a first estimate on
the other rows.

\subsection{A simple mixture sufficient for fixed $k$}

Use independent $\omega_i$ uniform on the unit disk
$\D\subset\C$ with respect to area, independent of the array.
Put
\begin{equation}\label{eq:simplemix}
                 b_j=\frac1{4k}\sum_i\omega_i Z_{ij}.
\end{equation}
These means meet the conditions above. We shall use the
elementary estimate, for $A\in\C$, $s>0$,
\begin{equation}\label{eq:disc}
         \EE_{\omega\in\D}\frac1{|A+s\omega|}
                             \ll\frac1{|A|+s}.
\end{equation}
If $|A|\ge2s$ use the triangle inequality. Otherwise the
translated disk is in the disk of radius $3s$ centred at
zero, on which $1/|z|$ has integral $6\pi s$.

Fix the array and take a norming functional for the vector
of norm $P_i$ at $t_*$. Denote the projected coefficients,
including the characters at $t_*$, by $c_j$, choosing
the orientation so that $\sum c_j Z_{ij}=P_i$.
In the projection of the shifted mean in \eqref{eq:condlow} with
\eqref{eq:simplemix}, the coefficient of $\omega_i$ is
$P_i/(4k)$. Fix all other disk variables and apply
\eqref{eq:disc}. Together with $W_i^*\ge m_i/2$ this gives
\begin{equation}\label{eq:simplerecip}
       \EE_\omega(1/W_i^*)\ll(m_i+P_i/k)^{-1}.
\end{equation}
This includes $P_i=0$ by the first bound in
\eqref{eq:condlow}. We use norming functionals only for
bounds valid at each fixed array, so no measurable choice
of functionals is needed.

For $i\in\sg$, \eqref{eq:selected} implies
$M_i\ll k^3(1+D_*)(m_i+P_i/k)$. Using \eqref{eq:ED},
we obtain $\EE(1/W_i^*)\ll k^3/M_i$.
With \eqref{eq:small}, \eqref{eq:rowfail} and a union
bound, this already proves the last bound of
\eqref{eq:fine} with $k^3$
in place of $k^{5/2}\lgk$. If one uses just the elementary
comparison and Remark~\ref{rem:fixedk}, replacing $k^2$
by $k^{5/2}$ in \eqref{eq:large} and the resulting bounds,
the same proof gives $k^{7/2}$ there. Both arguments
suffice for the full order in \eqref{eq:worst}.

\section{A density bound that moves with the mean}\label{sec:envelope}

The estimate of $\EE(1/W_i)$ has used only one power of
the radius. For the quadratic bound we will average over
a disk of possible means. There is a complication. As the
mean moves, the laws of \emph{all} the independent phases
can change. We need a common integrable bound on the
densities after an appropriate translation. It is important
that the translation need only follow the part of the mean
that comes from the smaller summands.

\begin{lem}\label{lem:envelope}
Let $c_j\in\C$ with $d_j=|c_j|$ in decreasing order and
$s^2=\sum_{j>4}d_j^2>0$. For independent phases of densities
\eqref{eq:tilt}, put
\[
        Y=\sum_j c_j\xi_j,\qquad \mu_b=\sum_{j>4}c_j b_j.
\]
There is a nonnegative function $P$ on the plane, depending
only on the $d_j$, such that for every choice of the $b_j$
\begin{equation}\label{eq:envelope}
  \PP\{Y\in\dd z\}\le P(z-\mu_b)\dd z,\qquad
                  \|P\|_1\ll1,\quad\|P\|_\infty\ll s^{-2}.
\end{equation}
Here $\dd z$ denotes planar area.
\end{lem}

\begin{proof}
First suppose $d_5<s/8$. Divide the indices $j>4$ into
ten groups each of squared mass at least $s^2/20$.
Stop on reaching that level nine times and take the rest
as the last group. Each stopped group costs at most
$(1/20+1/64)s^2$. Combine the groups into two blocks of
five. For each block, the centred sum has density bounded
by $C/s^2$ by the Fourier argument of Lemma~\ref{lem:plane}.
Its probability of having modulus at least $v$ is at most
$C\e^{-cv^2/s^2}$ by \eqref{eq:conc} on the real and
imaginary parts. In the convolution of the two densities
at $z$, either $|x|\ge|z|/2$ or $|z-x|\ge|z|/2$.
Apply the tail estimate to that factor and the supremum bound
to the other. This gives the common bound
$Cs^{-2}\e^{-c'|z|^2/s^2}$. Convolve it with $(3/2)^4$
times the law of the first four terms with uniform phases,
which dominates their actual law.

Suppose now $d_5\ge s/8$. We begin with the first five
terms and uniform phases, absorbing the arguments of the
coefficients into the angles $\theta_j$. Choose a pair
$a,b$ for which $|\sin(\theta_a-\theta_b)|$ is largest,
with a fixed rule for ties. We bound the contribution of
each choice to the law, keeping its original mass.

Fix the three remaining angles. Write $w$ for their vector
sum with their coefficients, and $T$ for the largest
absolute sine of a difference among the three angles.
Except on a null set $T>0$, and $\EE(1/T)\ll1$. Indeed,
after the first angle is fixed, both other angles must
satisfy a restriction of probability $O(u)$ if $T\le u$,
so $\PP\{T\le u\}\ll u^2$ for $0<u<1$.

On the part where $a,b$ are selected the absolute Jacobian
of the map from the two angles to their sum of vectors is
at least $d_a d_b T$. Away from critical values this map
has at most two preimages, by intersection of two circles.
Thus change of variables gives the following bound for
the contribution to the density of the five-term sum,
at the fixed three angles,
\begin{equation}\label{eq:annulus}
    \frac{C}{d_a d_b T}\one_{\{z-w\in A_{ab}\}},
    \qquad A_{ab}=\{z:|d_a-d_b|\le|z|\le d_a+d_b\}.
\end{equation}
The biased law on the five angles is dominated by $(3/2)^5$
times the uniform one.

For integers $l\ge0$ replace $A_{ab}$ in \eqref{eq:annulus}
by its closed $(l+2)s$-neighbourhood, average in the other
three uniform angles and sum over the ten pairs, including
the factor $(3/2)^5$. Call the result $P_l$. We have
\[
            \|P_l\|_\infty\ll s^{-2},\qquad
            \|P_l\|_1\ll(1+l)^2 .
\]
For the first estimate use $d_a,d_b\ge s/8$. For the
second, if $d_a\ge d_b$, the enlarged annulus has central
radius $d_a$ and half-width $d_b+(l+2)s$, with the inner
radius truncated at zero. Its area is
$O((1+l)^2d_a d_b)$, even when $d_a/d_b$ is large.

Finally let $X$ be the centred sum over $j>5$. It is
independent of the first five terms and satisfies
$\PP\{|X|\ge ls\}\ll\e^{-c l^2}$ as before. In $Y-\mu_b$
the shift of the first five terms is $X-c_5 b_5$.
On $ls\le|X|<(l+1)s$ the shift has modulus at most
$(l+2)s$, since $d_5\le s$. Thus we may take
$P=C\sum_{l\ge0}\e^{-c l^2}P_l$. All dominations hold
as measure inequalities.
\end{proof}

Suppose now that the vector $b$ itself is random and the
final phases are drawn conditionally on it. For any event
$E$ of the preliminary draws, if
$\PP\{\mu_b\in\dd z,\,E\}\le D\dd z$, then for any $x\in\C$,
\begin{equation}\label{eq:diskenv}
       \PP\{|Y-x|\le h,\,E\}\ll D h^2 .
\end{equation}
Indeed the contribution of $E$ to the law of $Y$ is
dominated by the convolution of this measure with $P$.
The estimate does not require a lower bound on $\PP(E)$.

\section{A mixture with smaller loss}\label{sec:clipping}

In \eqref{eq:simplemix} the denominator $4k$ ensures
$|b_j|\le1/4$ even if every term points in the same
direction. With independent disk variables the typical
size of the numerator is only of order $\sqrt k$.
We use a smaller denominator, cut off the large outputs
and add a second, weaker mixture to control the reciprocal
and the small-ball probability on the exceptional outcomes.
The issue is to control
the cutoff error after $t_*$ and the scalar projection
have been chosen from the array.

\subsection{A Hilbert space estimate}

\begin{lem}\label{lem:hilbert}
For a compact set $T\subset\C^N$ and vectors $u_j$ of norm
at most $a$ in a complex Hilbert space,
\begin{equation}\label{eq:hcomp}
   \EE_Z\sup_{c\in T}\Big\|\sum_j c_jZ_j u_j\Big\|^2
      \le C a^2\EE_Z\sup_{c\in T}\Big|\sum_j c_jZ_j\Big|^2 .
\end{equation}
\end{lem}

\begin{proof}
It suffices to treat unit vectors. After scaling we can
extend shorter vectors to unit vectors in a larger Hilbert
space and project back. On their span let $g(u)$ be a
linear complex Gaussian process obtained from independent
standard circular complex normals in an orthonormal basis,
normalized by $\EE|g(u)|^2=\|u\|^2$. Put
$s_j=g(u_j)/|g(u_j)|$ off the null event of a zero.
For any vector $v$, orthogonal projection onto $u_j$ and
independence on the perpendicular space give
\[
     \EE_g\big(s_j\overline{g(v)}\big)
                       = c_*\langle u_j,v\rangle ,
        \qquad c_*=\EE|g(u_j)|>0 ,
\]
with inner product linear in the first variable.
Cauchy--Schwarz and a supremum over unit $v$ give
\[
        c_*^2\Big\|\sum_j b_j u_j\Big\|^2
                   \le\EE_g\Big|\sum_j b_j s_j\Big|^2
\]
for all complex $b_j$. Insert $b_j=c_jZ_j$ and take the
supremum inside the expectation on the right. At each
fixed Gaussian draw the $Z_j s_j$ have the original
product law. This proves \eqref{eq:hcomp}.
\end{proof}

\subsection{Two disks and one cutoff}

Use two independent families $\omega_i,\omega'_i$ uniform
on $\D$, independent of the array. Define
\begin{align}
   H&=C_6\sqrt k\,\lgk,\qquad
   L_j=H^{-1}\sum_i\omega_i Z_{ij},\qquad
   \clip(z)=z/\max(1,|z|),                   \label{eq:clip}\\
   e_j&=L_j-\clip(L_j),\qquad
   b_j=\frac18\clip(L_j)+\frac1{8k}\sum_i\omega'_i Z_{ij}.
                                                        \label{eq:double}
\end{align}
At fixed disk variables the $b_j$ are independent across
columns. Rotating a whole column rotates $b_j$, so it has
mean zero. Also $|b_j|\le1/4$, as required.

For every fixed array, with $C_6$ sufficiently large,
\begin{equation}\label{eq:tailclip}
              \|e_j\|_{L^2(\omega)}\le(2k)^{-20}.
\end{equation}
Indeed, either the real or the imaginary part of the sum
in $L_j$ has absolute value at least $H/\sqrt2$ if
$|L_j|\ge1$. Each real summand is centred and bounded by
one, so its exponential moment at $\lambda$ is at most
$\cosh\lambda\le\e^{\lambda^2/2}$ by convexity. Thus the
probability is at most $4\e^{-H^2/(4k)}$ and $|e_j|\le k/H$.

For row $i$ let $T_i$ be the closure of the bounded set
\[
  \left\{\left(\phi(a_{ij})\chi_{ij}(t)
             \one_{\{j\notin T_\phi\}}\right)_{j\le N}:
                         t\in I,\ \|\phi\|\le1\right\}.
\]
It is compact, and we claim
\begin{equation}\label{eq:errsup}
    \EE_{\rm array}\sup_{c\in T_i}
       \EE_\omega\Big|\sum_j c_j e_j\Big|^2
                            \ll(2k)^{-40} M_i^2 .
\end{equation}
Write $Z_{ij}=Z_{1j} U_{ij}$. The relative array
$(U_{ij})$, with $U_{1j}=1$, is independent of the first
row, by invariance of uniform phases. Conditional on that
relative array, $e_j=Z_{1j}u_j(\omega)$ for some fixed
$u_j\in L^2(\omega)$ satisfying \eqref{eq:tailclip}.
Apply Lemma~\ref{lem:hilbert} with $T=T_i$ in this Hilbert
space. Its scalar second moment is
$\EE\max_I\wt F_i^2\ll M_i^2$ by \eqref{eq:conc},
\eqref{eq:trimrow} and \eqref{eq:vm}. This proves
\eqref{eq:errsup}. The order of the supremum and inner
expectation allows the time and functional to depend on
the entire array.

\subsection{Two uses of a random disk}

\begin{prop}\label{pr:recip}
With \eqref{eq:double}, for $i\in\sg$ and $h>0$ we have
\begin{equation}\label{eq:recip}
   \EE(1/W_i^*)\ll \frac{k^{5/2}\lgk}{M_i},\qquad
   \PP\{F_i^y(t_*)\le h\}\ll \frac{k^5\lgk^2 h^2}{M_i^2},
\end{equation}
where the final shifted row $F_i^y$ is evaluated with the new phases
$\xi_j$.
\end{prop}

\begin{proof}
Fix the row and write $M=M_i$, $\sigma=\sigma_i$.
Consider first the arrays with $\wt P_i<cM/(2k^2)$,
where $c$ is as in \eqref{eq:seltrim}. Then
\[
       1/m_i\ll1/\sigma\ll k^2(1+D_*)/M.
\]
Use $W_i^*\ge m_i/2$ and Lemma~\ref{lem:plane} conditionally.
By \eqref{eq:ED} the contributions are $O(k^2/M)$ and
$O(k^4h^2/M^2)$, respectively.

Fix one of the remaining arrays. Take a projection attaining
at least half of $\wt P_i$ in the modified row at $t_*$.
Let $c_j=\phi(a_{ij})\chi_{ij}(t_*)$ in the original row
and $T=T_\phi$. Choose the orientation so that
\[
              P=\sum_{j\notin T} c_j Z_{ij}
                            \gg M/k^2
\]
is real and positive. The selection of the four indices
is unaffected by this rotation. The remaining squared mass
is positive, so Lemma~\ref{lem:envelope} applies with
$\mu_b=\sum_{j\notin T}c_j b_j$. Moreover
\[
           |\mu_b+\phi(y_i(t_*))|\le W_i^*+2v_i\ll W_i^*
\]
by \eqref{eq:condlow} and \eqref{eq:vm}.
If on an event of the disk draws the law of $\mu_b$
with its original mass $p$ has density at most $D$,
its contributions to the two quantities on the left of
\eqref{eq:recip} are bounded by
\begin{equation}\label{eq:twouses}
                       C\sqrt{Dp},\qquad C D h^2.
\end{equation}
For the first integrate $C/|z|$ with
$z=\mu_b+\phi(y_i(t_*))$. Use the density bound inside
the disk of radius $\sqrt{p/D}$ and the mass bound outside. The second follows from \eqref{eq:diskenv},
using $x=-\phi(y_i(t_*))$ since the full norm dominates
the projected modulus.
Zero mass needs no estimate.

For brevity let all inner sums below run over $j\notin T$.
Write
\[
   L'=\sum_j c_j L_j,\qquad E'=\sum_j c_j e_j,\qquad
   A=\frac1k\sum_{\ell\ne i}\omega'_\ell\sum_j c_j Z_{\ell j}.
\]
Then
\[
             8\mu_b=L'-E'+A+\omega'_i P/k .
\]
Fix the $\omega'_\ell$ with $\ell\ne i$.
If $|E'|\le P/k$, the conditional law of $8\mu_b$ in
$\omega'_i$ is dominated by four times the uniform law on
the disk of centre $L'+A$ and radius $2P/k$. We may drop
the indicator of $|E'|\le P/k$ in this upper bound.
Integrating next over $\omega_i$ gives a density bound
$D\ll H^2/P^2$ for $\mu_b$, since the coefficient of
$\omega_i$ in $L'$ is $P/H$. Thus \eqref{eq:twouses} gives
the required estimates on this part.

On $|E'|>P/k$, use just the disk in $\omega'_i$.
The mass $p$ in the $\omega$ variables and the density
bound for the resulting measure satisfy
\[
  p\le \frac{Ck^6}{M^2}\sup_{c\in T_i}
                   \EE_\omega\Big|\sum_{j=1}^N c_j e_j\Big|^2,
         \qquad D\le C p k^2/P^2 .
\]
Here the supremum uses coefficients with zeros on the
removed indices. Equation~\eqref{eq:twouses} gives bounds
$C p k/P$ and $C p k^2 h^2/P^2$ on this part.
The displayed upper bound on $p$ has expectation
$O(k^6(2k)^{-40})$ in the array by \eqref{eq:errsup}.
Since $P\gg M/k^2$, these contributions are absorbed in
\eqref{eq:recip}. All final majorants are measurable
functions of the array. The projections were used only
at a fixed array.
\end{proof}

For fixed $k$ one can use \eqref{eq:simplemix} directly
with Lemma~\ref{lem:envelope}. On the arrays under
consideration, $P\gg M/k^2$. The conditional law of
$\mu_b$ then contains the independent translate
$\omega_i P/(4k)$, giving $D\ll k^2/P^2$ without
\eqref{eq:errsup}. This proves the quadratic estimate of
\eqref{eq:recip} with $k^6$ in place of $k^5\lgk^2$.

\section{Completion and consequences}\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{th:fine}]
Use \eqref{eq:double} for all the rows at the point $t_*$
of Section~\ref{sec:mix}. The phases $\xi_j$ have product Haar law by the density
calculation of Section~\ref{sec:mix}. The linear bound
$C h/m_i$ and the bound $C h^2/\sigma_i^2$ when $\sigma_i>0$
hold for every row by \eqref{eq:rowfail} and
\eqref{eq:condlow}. For $i\notin\sg$,
\eqref{eq:small} suffices. For $i\in\sg$ use also the
quadratic bound of Proposition~\ref{pr:recip} and
\[
       s_i\le \max\{\sigma_i,M_i/(k^{5/2}\lgk)\}.
\]
This proves \eqref{eq:pointfine}. The remaining implications
were shown after the statement.
\end{proof}

The substitution following Theorem~\ref{th:fine} now proves
\eqref{eq:quad} and \eqref{eq:explicit}.
Section~\ref{sec:dilates} gives the
lower bounds and Lemma~\ref{lem:linear} supplies the remaining
upper bound for $k=1$. This completes the proof of
Theorem~\ref{th:main}.

\subsection{A high-probability form for large maxima}

The linear estimate is needed in general, even for one
constant row. A different conclusion is useful when all
the target levels are large compared with the respective
weak norms.

\begin{cor}\label{cor:large}
For every $k\ge2$ there is a constant $a_k>0$ such that,
for $s\ge1$, except on an event of probability
at most $C\e^{-c s^2}$, a common time satisfies
\begin{equation}\label{eq:largeprob}
         F_i^y(t)\ge a_k Q_i-s v_i
                      \qquad(1\le i\le k)
\end{equation}
with $Q_i$ as in Theorem~\ref{th:fine}. One can take
$a_k=c_0/(k^3\lgk)$ with $c_0>0$ absolute.
\end{cor}

\begin{proof}
Apply \eqref{eq:pointfine} with $h_i=a_k Q_i$.
If $Q_i\le 2(1+B)m_i$ use the linear term. Otherwise
$Q_i\le2k^{5/2}\lgk\,s_i$ and we can use the quadratic
term. The total cost is $O(k a_k+k^6\lgk^2 a_k^2)$, so
the probability of simultaneous success is at least $1/2$
for small enough $c_0$. The positive part of
\[
       \inf_{t\in I}\max_i (a_k Q_i-F_i^y(t))/v_i
\]
is $1$-Lipschitz in the common angles and has an atom of
mass at least $1/2$ at zero. Its variance and hence its mean
are bounded absolutely as in \eqref{eq:ED}. Apply
\eqref{eq:conc}, increasing the absolute prefactor for
bounded $s$. For discontinuous targets first bound
the infimum by $s/2$ and use the remaining margin to
choose a time.
\end{proof}

For example, consider a sequence of systems on one
probability space with $k$ fixed and $K_I$ bounded.
If in system $n$ every $M_i/v_i$ is larger than
$A_k\sqrt{\log(2n)}$ with $A_k$ sufficiently large,
then almost surely all sufficiently late systems have
a common time with every $F_i(t)\ge c_k M_i$.
Indeed $Q_i\ge M_i/2$ eventually and we may take
$s=C_1\sqrt{\log(2n)}$ with $C_1$ large in
\eqref{eq:largeprob} and sum the exceptional probabilities.
Independence across systems is unnecessary.

\subsection{Negative moments of the common fraction}

For $0<p<1$ and fixed $k\ge2$, with the same supremum as
in Theorem~\ref{th:main},
\begin{equation}\label{eq:negative}
           \sup\EE R_I^{-p}\asymp_{k,p}(\log(2K))^{p/2}.
\end{equation}
All the upper bounds here apply also to $R_I^y$.
For the upper bound use
\[
             \EE R_I^{-p}
        =p\int_0^\infty r^{-p-1}\PP\{R_I\le r\}\dd r .
\]
Split at $\min\{1,1/\sqrt{\log(2K)}\}$, using
\eqref{eq:explicit} below the split and probability at
most one above it. For the lower bound the examples of
Section~\ref{sec:dilates} give a probability bounded below
at a fixed small multiple of $1/\sqrt{\log(2K)}$.
For $p\ge1$ the two cancelling phases already give an
infinite negative moment. Thus the threshold for a
uniform bound over all systems is independent of $k$
and $K$.

If every $M_i\ge A m_i$ the linear term in \eqref{eq:quad}
is absent. The same integral then gives
\begin{equation}\label{eq:negative2}
          \EE R_I^{-p}\ll_{k,p} (\log(2K_I))^{p/2}
                               \qquad(0<p<2).
\end{equation}
For large $K$ the two axes in \eqref{eq:axes} give the
matching order, since $M_i/m_i\gg\sqrt N$. Even for
a fixed sufficiently large $N$ the second negative
moment is infinite by \eqref{eq:lowerCLT}.
To go beyond order two we will use a further condition
on the size of the maxima relative to the cost of the
difference set.

\section{A transfer principle for linear sums}\label{sec:moments}

We now turn to Theorem~\ref{th:high}. For the moment forget
the characters. Keep just a family of linear sums and
suppose that we already know how to choose a time with
a useful value in every row. We show how to use this
information twice. For continuous phases we can recover it
locally, in a small neighbourhood of \emph{any} configuration
of the phases. The local move will use only two possible rotations per
coordinate. Its random part is exactly a sign sum. We
will therefore prove a result about signs first, allowing
a deterministic vector to be added at each time.

\subsection{The size of the values at one time}

Let $I$ now be any nonempty set. In each of $k$ complex
Banach spaces take bounded families $a_{ij}(t)$ for
$t\in I$, $1\le j\le N$. Write
\begin{equation}\label{eq:general}
   F_i(z,t)=\Big\|\sum_j a_{ij}(t) z_j\Big\|,\qquad
   \EE\sup_{t\in I}F_i(Z,t)=1,\qquad
   R(z)=\sup_{t\in I}\min_i F_i(z,t).
\end{equation}
We have normalized by the individual means for uniform
phases. Every supremum we take is measurable in the random
variables. Indeed the linear forms have uniformly bounded
coefficients, so the suprema are continuous in $z$.
For each row, time and $\|\phi\|\le1$, let
$d_j$ be the decreasing rearrangement of the moduli of
the coefficients $\phi(a_{ij}(t))$, extended by zero.
For an integer $q\ge2$ define
\begin{equation}\label{eq:lambda}
 \Lambda_i(q)=\sup_{t,\phi}\left(
       \sum_{j\le q}d_j+\sqrt q
          \left(\sum_{j>q}d_j^2\right)^{1/2}\right),
 \qquad \lambda=\max_i\Lambda_i(q).
\end{equation}
We will compare $\lambda$ with a measure of simultaneous
size. For $x\in[0,\infty)^k$ put
\begin{equation}\label{eq:hmean}
 \hm(x)=\left(\sum_i x_i^{-1}\right)^{-1},
 \qquad a=\EE\sup_{t\in I}\hm\big((F_i(Z,t))_{i\le k}\big),
\end{equation}
taking $\hm=0$ if any coordinate vanishes.
The reason for using the sum of reciprocals will appear
in \eqref{eq:inversedisks} below. We have
\begin{equation}\label{eq:hrelations}
   k^{-1}\EE R(Z)\le a\le\EE R(Z),\qquad a\le1/k,\qquad
   |\hm(x)-\hm(y)|\le\max_i|x_i-y_i|.
\end{equation}
Indeed $\hm$ lies between $\min_i x_i/k$ and $\min_i x_i$,
and is at most $\sum_i x_i/k^2$ by Cauchy--Schwarz.
Its partial derivatives in the interior are nonnegative
with sum $\hm^2\sum_i x_i^{-2}\le1$. Use continuity at
the boundary.

\begin{thm}\label{th:transfer}
Assume $a>0$ and $\lambda\le c a$ for a sufficiently
small absolute $c>0$. Let $\eps$ denote the vector of
independent fair signs. For any bounded deterministic
families $y_i(t)$ in the same spaces put
\[
       R_y(z)=\sup_{t\in I}\min_i
                  \Big\|y_i(t)+\sum_j a_{ij}(t)z_j\Big\|.
\]
For absolute constants $C>1$ and $b>0$ we have
\begin{align}
     \PP\{R_y(\eps)\le b a\}&\le\tfrac14\e^{-2q},
                                             \label{eq:gensign}\\
     \PP\{R_y(Z)\le r\}&\le (Cr/a)^{q/\log(C/a)}
                   \qquad(r>0).            \label{eq:generalbounds}
\end{align}
Both conclusions use the normalization in \eqref{eq:general}.
The parameters $a,\lambda$ are computed before adding $y$.
\end{thm}

In particular, if $A=\EE R(Z)>0$ it suffices that
$\lambda\le c A/k$. In the bounds one can then replace
$a$ by $A/k$, as is seen by first restricting to $Cr<A/k$.
For $k=1$ we have $a=1$. This includes the small-ball
problem for the norm of a single sum in a Banach space.

\subsection{Weak moments}

The expression in \eqref{eq:lambda} is the familiar
large-coordinate and square-sum formula for moments
of scalar Rademacher sums. See Hitczenko \cite{HitRad}
and the vector version in Dilworth and Montgomery-Smith
\cite[Corollary~3]{DMSvec}, given in terms of the weak
$K$-functional for $\ell^1,\ell^2$. We give the argument
used here, including the comparison of the two laws.

\begin{lem}\label{lem:khin}
For any complex scalars $c_j$ with ordered moduli $d_j$
and any integer $q\ge2$,
\begin{equation}\label{eq:khin}
   \Big\|\sum_j c_j Z_j\Big\|_{L^q}
   \asymp\Big\|\sum_j c_j\eps_j\Big\|_{L^q}
   \asymp\sum_{j\le q} d_j+
          \sqrt q\left(\sum_{j>q}d_j^2\right)^{1/2}.
\end{equation}
The comparison of the first two norms holds also for
Banach space coefficients and all real $q\ge1$.
All constants are absolute.
\end{lem}

\begin{proof}
Conditioning uniform phases on the signs of their real
parts gives conditional means $(2/\pi)\eps_j$.
Jensen's inequality gives the bound on the sign norm.
Conversely write the phases in law as $\eps_j Z_j$,
fix the $Z_j$ and split each multiplier into its real
and imaginary parts. A fixed real multiplier in $[-1,1]$
can be written as a mean of signs independently at each
index. Jensen and the triangle inequality give the
reverse bound with constant two. We can use this comparison
for row maxima by taking the space of bounded functions
on $I$ with the supremum norm.

For scalar phases let $s^2=\sum_{j>q}d_j^2$.
The upper bound follows by the triangle inequality on the
first $q$ terms and integration of \eqref{eq:conc} on the
real and imaginary parts of the rest. For the lower bound,
any subsum has $L^q$ norm bounded by that of the sum by
conditional Jensen. With probability at least $3^{-q}$ all
the first $\min(q,N)$ terms have real parts at least half their
moduli. This gives the term $\sum_{j\le q}d_j$ and also
suffices if $d_{q+1}\ge s/(2\sqrt q)$.

Otherwise form $q$ disjoint groups from the tail, stopping
each on reaching squared mass $s^2/(4q)$. Each completed
group uses less than $s^2/(2q)$, so this is possible.
The second and fourth moment bounds used for \eqref{eq:vm}
and Cauchy--Schwarz show that the modulus of each group
sum exceeds $s/(4\sqrt q)$ with probability bounded below
by an absolute positive constant. By rotational symmetry
its real part exceeds $s/(8\sqrt q)$ with probability
bounded below as well. Imposing this in all $q$ groups
has probability at least $c_0^q$ for an absolute $c_0>0$.
The resulting subsum supplies the term $\sqrt q\,s$.
\end{proof}

\section{Choosing projections on the sign cube}\label{sec:disk}

The first task is to pass from the mean in
\eqref{eq:hmean} to a set of sign configurations of
positive probability. We need information about several
heights at once, as well as the coefficients that
witness those heights. Write $T_i(t,\phi)$ for the indices
of the $q$ largest projected coefficients in
\eqref{eq:lambda}, using all indices if $N<q$ and
breaking ties by index.

\begin{lem}\label{lem:disk}
Under the hypotheses of Theorem~\ref{th:transfer} there
is an absolute $\delta>0$ such that the following holds
for any $y$ as there. With probability at least $1/4$
in the signs $\eps$ there are $t\in I$ and $\phi_i$
of norm at most one such that, with
\begin{align*}
 c_{ij}&=\phi_i(a_{ij}(t))\one_{\{j\notin T_i(t,\phi_i)\}},\\
 Y_i&=\left|\phi_i(y_i(t))+\sum_j c_{ij}\eps_j\right|,
\end{align*}
we have
\begin{equation}\label{eq:goodcube}
       \sum_i Y_i^{-2}\le 4/(\delta a)^2,\qquad
       \sum_j |c_{ij}|^2\le \lambda^2/q\quad(1\le i\le k).
\end{equation}
\end{lem}

\begin{proof}
Replace $F_i(z,t)$ by the supremum over $\phi$ of the
moduli of its scalar projections with the terms in
$T_i(t,\phi)$ removed. The change is at most $\lambda$
at every $z\in\T^N$, by \eqref{eq:lambda}. Each new row
is $\lambda/\sqrt q$-Lipschitz in the angles. Thus by
\eqref{eq:hrelations} the modified supremum in
\eqref{eq:hmean} has the same Lipschitz bound and its
expectation is at least $a-\lambda$.
By \eqref{eq:conc} it exceeds $a/2$ with probability
at least $3/4$ if $c$ is small enough.

Use independent uniform phases $U_j$ for this experiment.
At each successful $U$, choose a time and projections
as in the statement, before including the shifts, with
\begin{equation}\label{eq:alpha}
      \alpha_i=\left|\sum_j c_{ij}U_j\right|,
             \qquad \sum_i 1/\alpha_i\le3/a .
\end{equation}
This is possible by approximation of the suprema.
It is enough to treat each fixed $U$ separately. We will
bound the conditional probability of membership in a fixed
subset of the finite sign cube.

Draw $\omega$ uniformly on $\D$ independently of $U$.
Given $U,\omega$, draw independent signs with means
$\Real(\omega U_j)$. Do this for every $U$, including
the failures. For each fixed $\omega$, integration over
the independent $U_j$ gives exactly the product law of
fair signs.

Fix a successful $U$. The conditional mean of the $i$th
complex expression defining $Y_i$ is
\begin{equation}\label{eq:affine}
     \phi_i(y_i(t))+
       \frac\omega2 \sum_j c_{ij}U_j+
       \frac{\overline\omega}2\sum_j c_{ij}\overline{U_j}.
\end{equation}
Let $x_i$ denote its modulus. The real linear part of
\eqref{eq:affine} has operator norm at least $\alpha_i/2$.
Indeed for $w\mapsto A w+B\overline w$ one of the two
directions $1,\ii$ has image of modulus at least $|A|$.
Take the real projection on the output in the direction
of that image. A projection of the uniform disk on a
unit direction has bounded density. Hence, regardless
of the constant term,
\[
                   \PP_\omega\{x_i\le v\}\ll v/\alpha_i .
\]
For $u>0$ this gives
\begin{equation}\label{eq:inversedisks}
   \EE_\omega\sum_i\min\{1,u^2/x_i^2\}
            \ll u\sum_i1/\alpha_i\ll u/a .
\end{equation}
To see the first inequality, use the probability bound
below $u$ and on the ranges $2^l u<x_i\le2^{l+1}u$,
$l\ge0$, with weights $2^{-2l}$.

Take $u=\delta a$ with $\delta>0$ a sufficiently small
absolute constant. With probability at least $3/4$ in
$\omega$ the sum in \eqref{eq:inversedisks} is less than
one. Thus every $x_i>u$ and $\sum_i x_i^{-2}\le u^{-2}$.
For each such $\omega$ the conditional second moment
of the difference from \eqref{eq:affine} is bounded by
$\sum_j|c_{ij}|^2\le\lambda^2/q$. By Chebyshev and a
union bound the conditional probability that any $Y_i$
falls below $x_i/2$ is at most
$4\lambda^2/(q u^2)\le1/4$ after decreasing $c$.
This proves \eqref{eq:goodcube}, since $(3/4)^3>1/4$.
\end{proof}

\section{Separation on the sign cube}\label{sec:signs}

For a nonempty subset $B$ of the sign cube define
\[
     d_T(x,B)=\operatorname{dist}_2
       \left(0,\operatorname{conv}
       \{(\one_{\{x_j\ne z_j\}})_{j\le N}:z\in B\}\right).
\]
We will use the convex distance inequality of Talagrand
\cite[Theorem~4.1.1]{TalConvex},
\begin{equation}\label{eq:tal}
       \EE\exp(d_T(\eps,B)^2/4)\le1/\PP\{\eps\in B\}.
\end{equation}
We give the two-point induction below.

\begin{proof}[Proof of \eqref{eq:gensign}]
Let $u=\delta a$ as in the proof of Lemma~\ref{lem:disk}.
Take $B=\{x:R_y(x)\le u/8\}$, which we can assume nonempty.
Fix a sign vector $x$ satisfying \eqref{eq:goodcube} with
a time and projections as there. For each $z\in B$, at that
time some row has original shifted norm at most $u/8$.
Its projected sum with the $q$ terms removed, including
the shift, has modulus at most
\[
                u/8+\lambda\le u/4\le Y_i/2 .
\]
Here $Y_i$ is evaluated at $x$ and we used $Y_i\ge u/2$.
The offending row $i$ can depend on $z$. Define the
weights using all rows together,
\begin{equation}\label{eq:weightcube}
       w_j=\left(\sum_i |c_{ij}|^2/Y_i^2\right)^{1/2},
       \qquad \|w\|_2\le 2\lambda/(u\sqrt q)
\end{equation}
by \eqref{eq:goodcube}. Subtraction cancels the shifts.
For the row identified above,
\[
   Y_i/2\le\Big|\sum_j c_{ij}(x_j-z_j)\Big|
                \le2 Y_i\sum_{j:x_j\ne z_j} w_j .
\]
Thus every disagreement vector, and hence every point of
their convex hull, has inner product at least $1/4$ with
$w$. By \eqref{eq:weightcube},
$d_T(x,B)\ge u\sqrt q/(8\lambda)$. Since the good vectors
have probability at least $1/4$, \eqref{eq:tal} gives
\[
        \PP\{\eps\in B\}\le4\exp(-u^2q/(256\lambda^2)).
\]
Taking $c$ small enough in $\lambda\le c a$ gives
\eqref{eq:gensign} with $b=\delta/8$.
\end{proof}

\begin{proof}[Binary case of \eqref{eq:tal}]
Induct on the dimension, starting with dimension zero.
Let the two sections of $B$ in the last coordinate be
$B_1,B_2$ of probabilities $p\ge s$ on the smaller cube.
At a point in the first half of the cube use just
the first section, at squared distance $d_1^2$ in the
smaller cube. On the other half, for $s>0$ and
$0\le\theta\le1$, use a convex combination with weight
$\theta$ on the first section. The squared distance is
at most
\[
                \theta d_1^2+(1-\theta)d_2^2+\theta^2 .
\]
Indeed the last coordinate of the combination is $\theta$
and the squared Euclidean norm is convex.
By H\"older and induction the left-hand side of
\eqref{eq:tal} is at most
\[
       \frac1{2p}\left(1+\e^{\theta^2/4}
                                  (s/p)^{-(1-\theta)}\right).
\]
Choose $\theta=1-s/p$. We have
\[
     \theta^2/4-(1-\theta)\log(1-\theta)
       \le\theta\le\log\frac{2+\theta}{2-\theta}.
\]
Both comparisons follow by differentiation, using
$\log(1-\theta)\le-\theta$ in the first.
Substitution gives $2/(p+s)$ as required. If $s=0$,
use only the first section in both halves and obtain
$(1+\e^{1/4})/(2p)\le2/p$.
\end{proof}

\subsection{An induction directly on the weights}\label{sec:weighted}

Here is another way to finish the argument from
\eqref{eq:weightcube}. Suppose that for each $x$ in a
set $A$ we have real weights $w_j$ with
$\sum_j w_j^2\le H$ and
$\sum_{j:x_j\ne z_j} w_j\ge h$ for all $z\in B$, where
$H>0$ and $h\ge0$. Then
\begin{equation}\label{eq:weighted}
        \PP(A)\PP(B)\le\exp(-h^2/(4H)).
\end{equation}
In our case $h=1/4$ and $H=4\lambda^2/(u^2q)$.

We prove $\PP(B)\EE\exp(f(x))\le1$ whenever at each
$x$ we can choose real $v_j$ with
\[
      f(x)\le\sum_j
         \left(v_j\one_{\{x_j\ne z_j\}}-v_j^2\right)
                                \qquad(z\in B).
\]
Indeed we may then use $v_j=hw_j/(2H)$ on $A$ and zero
outside $A$, with $f=\one_A h^2/(4H)$, to get
\eqref{eq:weighted}.

The assertion is immediate in dimension zero or for empty
$B$. Use the same sections as above with $p\ge s$ and
$p>0$. Write $f_1,f_2$ for the two restrictions and let
$t$ be the last weight at a point of the second half.
Both $t$ and the remaining weights may depend on the point.
By induction, comparing the first half to the first
section of $B$ and the second half successively to both,
\[
   p\EE\e^{f_1}\le1,\qquad
   p\EE\e^{f_2+t^2-t}\le1,\qquad s\EE\e^{f_2+t^2}\le1 .
\]
Set $r=s/p$. For any real $t$,
\begin{align*}
 (1-r)\e^{t^2-t}+r^2\e^{t^2}
    &\ge (1-r+r^2)(1+t^2)-(1-r)t\\
    &\ge r+(1-r)^2/2\ge(1+r)/(3-r).
\end{align*}
Use $\e^x\ge1+x$, then $1-r+r^2\ge1/2$ in the
quadratic term and complete the square. The last comparison
reduces to $(1-r)^3\ge0$. Multiply by $p\e^{f_2}$
and average. The two estimates on the second half with
weights $1-r,r$ give $(p+s)\EE\e^{f_2}\le3-r$.
The first half gives $(p+s)\EE\e^{f_1}\le1+r$.
Adding and dividing by four completes the induction.

\section{Two rotations and a change of scale}\label{sec:arcs}

There is a direct reason to allow the shifts $y_i(t)$
in \eqref{eq:gensign}. At any starting configuration of
phases, rotating each one by the same small angle, with
the directions chosen independently, produces a sum of
signs about a large deterministic centre. The sign estimate
is uniform in that centre. We will use it to bound the
probability of entering a small sublevel set, then reverse
the direction of the transition.

\begin{proof}[Proof of \eqref{eq:generalbounds}]
Write $X_i(t,z)=\sum_j a_{ij}(t)z_j$ and let $\mu$ be
product Haar measure on $\T^N$. For $0<\tau\le1$ take
the transition $P_\tau$ given by
\begin{equation}\label{eq:transition}
        z'_j=z_j\left(\sqrt{1-\tau^2}+\ii\tau\eps_j\right).
\end{equation}
The joint law of $z,z'$ under $\mu$ and this transition
is symmetric. Indeed the increment is independent of $z$
and has the same law as its inverse. For each fixed
increment $w$, change variables from $z$ to $zw$ and
then integrate in $w$. Hence for Borel sets $B,E$,
\begin{equation}\label{eq:reversal}
   \int_E P_\tau(z,B)\dd\mu(z)
                      =\int_B P_\tau(z,E)\dd\mu(z).
\end{equation}

\smallskip\noindent\emph{Entering a small sublevel set.}
Let $B_r=\{z:R_y(z)\le r\}$, $p_r=\mu(B_r)$, $A=ba$
and $r=A\tau$, with $b$ from \eqref{eq:gensign}.
For every fixed $z$ we have
\[
       \frac{X_i(t,z')+y_i(t)}{\tau}
          =\frac{\sqrt{1-\tau^2}\,X_i(t,z)+y_i(t)}{\tau}
                     +\sum_j \ii z_j a_{ij}(t)\eps_j .
\]
The rotation of the coefficients by $\ii z_j$ is the
same in every row of column $j$. Thus for uniform phases
the entire system has its original law. Its normalization,
$a$ and $\lambda$ are unchanged. The first term on the
right is an allowed shift. Applying \eqref{eq:gensign} gives
\begin{equation}\label{eq:enter}
              P_\tau(z,B_r)\le\tfrac14\e^{-2q}
                               \qquad(z\in\T^N).
\end{equation}

\smallskip\noindent\emph{Staying below a larger level.}
The expectation in the signs of the supremum over $i,t$
of the norm of the sign sum in the last display is at most
$C_0 k/2$, by Lemma~\ref{lem:khin} and the normalization.
Put $T(z)=\sup_{i,t}\|X_i(t,z)\|$.
By Markov's inequality, for every $z$, with probability
at least $1/2$,
\begin{equation}\label{eq:stay}
           R_y(z')\le R_y(z)+\tau^2 T(z)+C_0 k\tau .
\end{equation}
Indeed $1-\sqrt{1-\tau^2}\le\tau^2$, so the last two
terms bound the change in every norm. When $y=0$ the
term in $T$ can be dropped, since multiplication by
$\sqrt{1-\tau^2}$ decreases every original norm.

To handle all $y$, remove the $q$ largest terms in each
projection as in Lemma~\ref{lem:disk}. Then $T$ changes
by at most $\lambda$. Its modified version is
$\lambda/\sqrt q$-Lipschitz in the angles and has mean at
most $k+\lambda$. By \eqref{eq:conc} and $\lambda\le1$
there is an absolute $C_1$ large enough that
\begin{equation}\label{eq:rejected}
         \mu\{T>C_1 k/\tau\}\le\tfrac12\e^{-2q/\tau^2}.
\end{equation}

\smallskip\noindent\emph{Iteration.}
Take $D=1+(C_0+C_1)k/A\ge\e$. Set
$E=B_r\cap\{T\le C_1 k/\tau\}$. If $\mu(E)\ge p_r/2$,
then \eqref{eq:stay}, \eqref{eq:reversal} and
\eqref{eq:enter} give
\[
 \frac{p_r}{4}\le\int_E P_\tau(z,B_{Dr})\dd\mu(z)
    =\int_{B_{Dr}}P_\tau(z,E)\dd\mu(z)
    \le \frac{\e^{-2q}}4 p_{Dr}.
\]
Otherwise \eqref{eq:rejected} gives $p_r\le\e^{-2q/\tau^2}$.
As $\tau^{-2}\ge\log(1/\tau)$ and $\log D\ge1$,
\begin{equation}\label{eq:iteration}
    p_r\le \max\left\{\e^{-2q}p_{Dr},
                       (r/A)^{2q/\log D}\right\}\qquad(0<r\le A).
\end{equation}
This is a recursion with the exact scaling needed for
$p_r\le (r/A)^{2q/\log D}$. The bound is trivial for
$r\ge A$, and descending from the first $D^j r\ge A$
proves it for every $r>0$. Since $k\le1/a$, we have
$\log D\le2\log(C/a)$ for a sufficiently large absolute
$C\ge1/b$. This gives \eqref{eq:generalbounds} when $Cr<a$.
The other case is immediate.
\end{proof}

\section{High moments for Fourier sums}\label{sec:powers}

\subsection{An explicit criterion}

Return to the characters of \eqref{eq:rows}, normalizing
each row by $M_i$ before computing $\lambda$ in
\eqref{eq:lambda}. The moduli used there are independent
of $t$. Set
\[
                   \Jk=k^{7/2}\lgk .
\]

\begin{prop}\label{pr:fourierhigh}
For absolute $c_1>0$ sufficiently small, if
\begin{equation}\label{eq:highcrit}
   \lambda\le c_1\min\{1/\Jk,\sqrt q/(k\LK)\},
\end{equation}
then for all bounded deterministic targets
\begin{equation}\label{eq:highexplicit}
 \PP\{R_I^y\le r\}\le(C\Jk r)^{c q/\log(2k)},\qquad
 \PP\{R_I^{\pm,y}\le c/\Jk\}\le \e^{-q}.
\end{equation}
Here $r>0$, the constants are absolute, and $R_I^{\pm,y}$
uses the sign means $M_i^\pm$.
\end{prop}

\begin{proof}
We show that $a\gg1/\Jk$ for the normalized rows in
\eqref{eq:hmean}. This is immediate for $k=1$. For
$k\ge2$, take the rows with the $q$ largest terms removed
separately in every scalar projection. As in
\eqref{eq:trimrow}, these are Fourier sums in the space
of bounded functions of $\phi$. Denote their values and
parameters by $F_i',M_i',m_i',v_i',\sigma_i',s_i'$.
The second removal defining $\sigma_i'$ uses four terms
as usual. In particular
\begin{equation}\label{eq:trimhigh}
      |M_i'-1|\le\lambda,\qquad
      k\sigma_i'\LK\le k v_i'\LK
                         \le k\lambda\LK/\sqrt q\le c_1 .
\end{equation}

Apply \eqref{eq:pointfine} with zero shifts to these rows
at the same random point $t_*$. When $M_i'\ge2B m_i'$,
\eqref{eq:scales} and \eqref{eq:trimhigh} give
$s_i'\gg 1/(k^{5/2}\lgk)$. Thus
\[
   \PP\{F_i'(t_*)\le h\}\ll\min\{1,k^5\lgk^2 h^2\},\qquad
   \EE\big(1/F_i'(t_*)\big)\ll k^{5/2}\lgk .
\]
The second bound follows by integrating the first at
$h=1/u$ in $u>0$. By Markov the sum of these reciprocals
is at most $C_2\Jk$ with probability at least $3/4$.
For all other rows $m_i'\gg1$, so the probability
that any of them is below $c_2/k$ is at most $1/4$ when
$c_2$ is small. Their reciprocals then total at most
$k^2/c_2$. At least half the time we have thus achieved
$\hm((F_i'(t_*))_i)\gg1/\Jk$.

On passing to the original normalized rows, $\hm$ changes
by at most $\lambda$ at every time. Taking a supremum
and using that the final phases have product Haar law
gives $a\gg1/\Jk$. Choose $c_1$ small enough for this
estimate and for $\lambda\le ca$ in
Theorem~\ref{th:transfer}. Its bounds give
\eqref{eq:highexplicit}, since $\log(C\Jk)\ll\log(2k)$
and $M_i^\pm\asymp M_i$ by Lemma~\ref{lem:khin}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:high}]
By Lemma~\ref{lem:khin} applied to every projection and
to the norm of each whole row on $I$,
\[
             \lambda\asymp\max_i W_i(q)/M_i
                     \asymp\max_i W_i^\pm(q)/M_i^\pm .
\]
Take $q\ge\log(2K_I)$ and apply
Proposition~\ref{pr:fourierhigh}.
\end{proof}

\subsection{Two ways to obtain a large exponent}

In terms of $d$ in \eqref{eq:dimension}, Cauchy--Schwarz
gives $\lambda\le2\sqrt{q/d}$. Thus it suffices that
\begin{equation}\label{eq:highdimension}
     d\ge C_3\max\{\Jk^2,k^2\log(2K_I)\}
\end{equation}
to use $q=\lfloor c_3 d/\Jk^2\rfloor$ in
\eqref{eq:highexplicit}, with $c_3$ small and then $C_3$
large. This also works with $M_i^\pm$ in the definition
of $d$ up to constants, since both second moment scales
equal $v_i$.

For an example where $d$ misses a large exponent, use the
entire $n$-torus as $I$, with $n$ coordinate characters of
coefficient one and a constant character of coefficient
$\eta n$ for a small fixed $\eta>0$. Repeat this scalar
row $k$ times. Its maximum equals $(1+\eta)n$ for each
realization, since the $n$ angles may be chosen separately.
Thus $d=(1+\eta)^2n^2/(n+\eta^2n^2)$ remains bounded.
For $q\le n$ the expression in \eqref{eq:lambda} after
normalization is at most $\eta+q/n+\sqrt{q/n}$.
Taking $\eta$ sufficiently small in terms of $k$, we may
use $q=\lfloor c_k n\rfloor$ for large $n$, even with
arbitrary targets.

For any system satisfying the first part of
Theorem~\ref{th:high},
\begin{equation}\label{eq:highneg}
   \left(\EE(R_I^y)^{-p}\right)^{1/p}\ll_k 1
                        \qquad(0<p\le c_k q/2).
\end{equation}
Indeed integration at the split $r=1/C_k$ gives the bound
$C_k^p(1-p/(c_k q))^{-1}$ before taking the $p$th root,
and $-\log(1-u)\le2u$ for $0\le u\le1/2$.
The condition on the difference set is essential for
such conclusions. For the two axes of \eqref{eq:axes}
we have $d\asymp\log(2K_I)\asymp N$, yet even the
second negative moment diverges. In particular one cannot
replace the logarithm in \eqref{eq:highdimension} by a
function of smaller order as $K_I\to\infty$.

\section{Sharp exponents with distinct primes}\label{sec:pairs}

The powers of $d$ in the two probability estimates following
Theorem~\ref{th:high} cannot be increased in order.
To see the basic mechanism take the full $n$-torus and
use each of the $n$ coordinate characters twice in a
scalar row, with all coefficients equal to one. Repeat the
row as desired. Its maximum equals
$\sum_{j=1}^n|Z_j+Z_j'|$ for independent pairs of phases.
With fair signs the mean is $n$, $d=n/2$ and the whole
sum vanishes identically with probability $2^{-n}$.
With uniform phases the mean is $4n/\pi$ and the
probability of falling below a fraction $r$ of it is
at least $(c r)^n$, by near cancellation in each pair.

One might attribute the failure for signs to repeated
characters. We can realize both orders on $[0,1]$ with
distinct prime frequencies. We will use the same two
speeds as in our opening question, now choosing the
support among all primes.

\begin{prop}\label{pr:pairs}
For every $n\ge1$ and $0<r_0<1$ there are $2n$ distinct
primes $p_j,p'_j$ such that for
\[
       D(t)=\sum_{j=1}^n
         \big(f(p_j)p_j^{-\ii t}+f(p'_j)(p'_j)^{-\ii t}\big)
\]
the two rows $|D(2t)|,|D(3t)|$ on $I=[0,1]$ have mean
maxima between $n/2$ and $2n$ under either law.
For $r_0\le r\le1$ one has
\begin{align}
    (c r)^n&\le \PP\{R_I\le r\}\le(Cr)^n,       \label{eq:pairphase}\\
     2^{-n}&\le \PP\{R_I^\pm\le r\}
            \le \PP\{\operatorname{Bin}(n,1/2)\le3nr\}.
                                                \label{eq:pairsign}
\end{align}
In particular the probability in \eqref{eq:pairsign} is
exactly $2^{-n}$ for $r_0\le r<1/(3n)$.
\end{prop}

\begin{proof}
Put $\tau=r_0/100$. Choose the pairs with
\[
   \lambda_j=\log p_j,\qquad
   0<\log p'_j-\lambda_j<\tau,\qquad
   \lambda_1\ge10,\qquad \lambda_{j+1}\ge200\lambda_j .
\]
Such close pairs exist arbitrarily far out. Otherwise
the large primes would grow at least geometrically and
their reciprocal sum would converge. The finite Euler
products at one would then be bounded, contrary to the
divergence of the harmonic series.

For any angles $\theta_j$ there is a $t\in[0,1]$ with
$|p_j^{-\ii t}-\e^{\ii\theta_j}|\le\pi/199$ for every $j$.
Start at $1/2$ and successively meet the $j$th target
exactly by changing the time by at most $\pi/\lambda_j$.
These changes total less than $1/2$. All subsequent changes
affect the $j$th angle by at most $\pi/199$.

Write $B_j=f(p_j)+f(p'_j)$, $B=\sum_j|B_j|$.
Take $\beta_j=\arg B_j\in[-\pi,\pi]$, using zero if
$B_j=0$. The choice $\theta_j=-2\beta_j/5$ gives
\[
      \beta_j+2\theta_j=\beta_j/5,\qquad
      \beta_j+3\theta_j=-\beta_j/5 .
\]
Thus at the selected time, for $a=2,3$ together,
\[
   \Real D(at)\ge
      \big(\cos(\pi/5)-3\pi/199\big)B-3n\tau
                         \ge(3/4)B-3n\tau.
\]
For every $t\in[0,1]$, $|D(at)|\le B+3n\tau$.
The mean of $B$ is $4n/\pi$ for phases and $n$ for signs.
The asserted bounds on the mean maxima follow, using also
$|D(at)|\le2n$.

Since $r\ge r_0$, for the common ratio $R$ with either
of the two normalizations we have
\begin{equation}\label{eq:pairincl}
      \{B\le nr/4\}\subset\{R\le r\}\subset\{B\le5nr\}.
\end{equation}
For signs $B/2$ has the binomial law in \eqref{eq:pairsign}.
For phases $|B_j|=2\sin(\Theta_j/2)$ with independent
uniform $\Theta_j$ on $[0,\pi]$. Imposing $\Theta_j\le r/4$
for every $j$ proves the lower bound. For the upper bound
use $|B_j|\ge2\Theta_j/\pi$ and the volume of a simplex,
giving $(5nr/2)^n/n!\le(5\e r/2)^n$.
\end{proof}

Here $v_i=\sqrt{2n}$, so $n/8\le d\le2n$.
The dependence of the primes on $r_0$ matters.
For any fixed support and any phases, each of $D(2t)$
and $D(3t)$ is entire and is nonzero for $t$ sufficiently
far up the positive imaginary axis, where the largest prime
dominates. The union of their zero sets in $[0,1]$ is finite.
Consequently the common ratio is positive everywhere on
the phase torus and has a positive minimum by compactness.
Proposition~\ref{pr:pairs} concerns what can hold uniformly
over the prime supports.

\section{A mean maximum on one band of primes}\label{sec:primes}

We finish by estimating the individual maxima needed for
\eqref{eq:fullintro}. For large real $X$ let
\[
              \pt=\{p:X/2<p\le X\},\qquad L=\#\pt.
\]
We use $L\asymp X/\log X$ from the prime number theorem.
For fixed $0<b_0\le b_1$ let $b_0\le|b_p|\le b_1$ on
$\pt$ and put
\[
       M(T)=\EE\max_{t\in I}\left|
                   \sum_{p\in\pt} b_p Z_p p^{-\ii t}\right|
\]
on a closed interval $I$ of length $T>0$. Constants in
this section may depend on $b_0,b_1$.

\begin{prop}\label{pr:band}
For fixed $0<\delta<1$,
\begin{equation}\label{eq:band}
       M(T)\asymp_\delta\sqrt{L\log(2+T)}
                     \qquad(0<T\le\exp(X^{1-\delta})).
\end{equation}
For every $c>0$ one has $M(T)\asymp_c L$ if $T\ge\exp(cX)$.
More generally, for $T\ge X$ and an absolute $c_0>0$
sufficiently small, put
\[
        m=\min\big\{\lfloor\log T/\log X\rfloor,
                              \lfloor c_0 L\rfloor\big\}.
\]
Then
\begin{equation}\label{eq:intermediate}
    \sqrt{L m\log(\e L/m)}\ll M(T)
                      \ll\min\{L,\sqrt{L\log(2+T)}\}.
\end{equation}
All these bounds hold with signs as well, uniformly in
the location of the interval.
\end{prop}

By Lemma~\ref{lem:khin} it suffices to treat uniform phases.
The upper bound follows from the slow change of the sum
after multiplication by $X^{\ii t}$. All new frequencies
have modulus at most $\log 2$. On any interval of length
one the maximum is bounded by the modulus at the start
plus the integral of the modulus of the derivative.
The expectation is $O(\sqrt L)$, by second moments at each
point. This maximum is $O(\sqrt L)$-Lipschitz in the
angles. Cover by $O(1+T)$ unit intervals, use
\eqref{eq:conc} on each and integrate the resulting tail
capped at one. The other bound $O(L)$ is immediate.

\subsection{A separation test for two times}

Put
\[
               B(u)=\frac1L\sum_{p\in\pt}p^{\ii u}.
\]
We seek a list in $I$ such that $|B(t-s)|\le1/2$
for any two distinct members. If the measure of
$\{|u|\le T:|B(u)|>1/2\}$ is $V$, we can choose
at least $T/V$ such points. Each choice removes a
translate of a set of measure at most $V$.

For $8\le T\le X$, any segment of length $X/T$ contains
at most $C L\log(2T)/T$ members of $\pt$.
Indeed, the integers in its intersection with $(X/2,X]$
form a list of $h\le X/T+1$ consecutive integers ending
at some $n\le X$ if the list is nonempty.
Every prime in the list exceeds $h$ and divides
$\binom nh$. Use
\[
      \log\binom nh\le h\log(\e n/h)
                       \ll (X/T)\log(2T)
\]
and the lower bound $\log(X/2)$ for each contribution.
Majorizing the indicator of $[-T,T]$ by
$\exp(1-(u/T)^2)$ and taking the Gaussian Fourier transform
gives
\begin{equation}\label{eq:shortpack}
 \frac1T\int_{-T}^T |B(u)|^2\dd u
   \ll L^{-2}\sum_{p,p'\in\pt}
            \exp\big(-T^2\log^2(p/p')/4\big)
   \ll \frac{\log(2T)}{T}.
\end{equation}
For the last step use $|\log(p/p')|\ge|p-p'|/X$ and sum
in segments of length $X/T$ on either side of $p$.
It follows that a list of at least $cT/\log(2T)$ points
is available.

For $T\ge X$ use the integer $m$ in
Proposition~\ref{pr:band}. Write
\[
          B(u)^m=\sum_{n\le X^m} a_n n^{\ii u}.
\]
The $a_n$ are nonnegative of sum one, and $a_n\le m!/L^m$
by unique factorization. Distinct frequencies have separation
at least $X^{-m}\ge1/T$. Thus at any fixed frequency the
sum of the Gaussian weights as in \eqref{eq:shortpack}
is bounded by $1+2\sum_{j\ge1}\exp(-j^2/4)$.
Consequently
\[
          \frac1T\int_{-T}^T |B(u)|^{2m}\dd u
                               \ll m!/L^m .
\]
We get $V/T\ll(4m/L)^m$. With $c_0$ small the logarithm
of the available list size is at least a constant times
$m\log(\e L/m)$. For $X\le T\le\exp(X^{1-\delta})$ and
$X$ large in terms of $\delta$, this is
$\gg_\delta\log T$, since
$m\ge\log T/(2\log X)$ and $\log(L/m)\ge(\delta/2)\log X$.
For $T\ge\exp(cX)$ it is $\gg_c L$.

\subsection{From the list to the expected maximum}

The last step is a Sudakov minoration. We recall why
the one for signs due to Talagrand, as stated in
\cite[Theorem~2.7]{BedLat}, suffices. At each of the $D\ge2$
points in the list, put the real and imaginary parts of
the coefficients $b_p p^{-\ii t}$ in a real vector of
length $2L$. These vectors have coordinates bounded by
$b_1$ and pairwise distances at least $b_0\sqrt L$, by the
separation test. The theorem gives a lower bound
$\gg\min\{\sqrt{L\log D},L\}$ for the expected maximum
of their inner products with a vector of independent signs.
Splitting the two blocks of signs shows that this expectation
is at most twice the sign mean maximum. Lemma~\ref{lem:khin}
then gives the same order of lower bound for phases.

Here is a direct proof using Gaussian comparison.
Use independent circular complex Gaussians $g_p$ with
$\EE|g_p|^2=1$.
The real Gaussian variables
\[
           U_t=\Real\sum_{p\in\pt} b_p g_p p^{-\ii t}
\]
on the list satisfy
\[
     \EE(U_t-U_s)^2
       =\tfrac12\sum_{p\in\pt}|b_p|^2|p^{-\ii t}-p^{-\ii s}|^2
       \ge b_0^2 L(1-\Real B(t-s))\ge b_0^2 L/2
\]
for distinct $t,s$. The Sudakov--Fernique comparison
\cite[Theorems~1.1 and~1.2]{ChatSF} with independent real centred normals $V_t$ of variance
$b_0^2L/4$ gives
\begin{equation}\label{eq:gausslist}
             \EE\max_t U_t\ge \EE\max_t V_t
                              \gg\sqrt{L\log D}.
\end{equation}
For the last bound, let $t_1$ be the first point of the
list. Subtract $V_{t_1}$ from the maximum.
With probability bounded below $V_{t_1}\le0$ and some other
$V_t$ exceeds a small constant times $\sqrt{L\log D}$,
by integrating the standard normal density on a unit
interval above the corresponding threshold.

We recall the interpolation argument of \cite[Section~2]{ChatSF}.
Take $U,V$ independent
and apply the function
$\beta^{-1}\log\sum_t\exp(\beta x_t)$ to
$x=\sqrt v\,U+\sqrt{1-v}\,V$ for $\beta>0$ and $0<v<1$.
With $\pi_t=\exp(\beta x_t)/\sum_s\exp(\beta x_s)$,
differentiation and Gaussian integration by parts give
the derivative of the expectation as
\[
   \frac\beta4\sum_{s,t}\EE(\pi_s\pi_t)
          \left(\EE(U_t-U_s)^2-\EE(V_t-V_s)^2\right)\ge0 .
\]
Indeed the Hessian has entries
$\beta(\pi_t\one_{\{s=t\}}-\pi_s\pi_t)$, and the derivative
is half the sum of their expectations against the difference
of covariance matrices. Pass to the endpoints by continuity
and let $\beta\to\infty$, with approximation error at most
$\log D/\beta$.

Finally write $g_p=R_p Z_p$ with independent radii and
phases. Fix the radii and split them as
$\min(R_p,A)+(R_p-A)_+$. The expected maximum of the
modulus for the first part is at most $A M(T)$ by
writing the multipliers divided by $A$ as means of signs.
For the second part, \eqref{eq:conc} applied to the real
parts at the individual points bounds the conditional
expectation of their maximum by
\[
          C\sqrt{\log(2D)\sum_{p\in\pt}(R_p-A)_+^2}.
\]
Take expectation over the radii. Since
$\EE(R_p-A)_+^2\to0$, a fixed sufficiently large $A$
bounds this contribution by half the lower bound in
\eqref{eq:gausslist}. Hence $M(T)\gg\sqrt{L\log D}$.
For bounded $T$ a single point gives $M(T)\gg\sqrt L$
by \eqref{eq:vm}. This proves Proposition~\ref{pr:band}.

\section{Conditioning on the smaller primes}\label{sec:lastprimes}

The targets in Theorem~\ref{th:high} allow us to keep all
the composite terms of a multiplicative sum. We give
the result for several affine functions of the same time.
The coefficients on the composite terms can even be chosen
after seeing all the smaller prime values.

\begin{thm}\label{th:last}
Fix $k$, real $d_i\ne0$, $0<b_0\le b_1$ and $0<\delta<1$.
Write $\mathcal F$ for the information in the values of $f$
at primes $p\le X/2$. Consider the sums
\begin{equation}\label{eq:full}
     S_i(t)=\sum_{n\le X} b_{in} f(n)n^{-\ii(u_i+d_i t)}
                                +g_i(t)
\end{equation}
on a closed interval $I$ of length $T$. Here $u_i$ are
real, the $b_{in}$ are complex, $b_0\le |b_{ip}|\le b_1$
for $X/2<p\le X$, and the $g_i$ are bounded continuous
functions. With $I,d_i$ fixed, the $u_i,b_{in},g_i$ may be
$\mathcal F$-measurable, the $g_i$ being viewed as random
elements of $C(I)$.
For $X,T$ sufficiently large with $T\le\exp(X^{1-\delta})$
let $H=\log(2+T)$ and $V=\sqrt{(X/\log X)H}$.
With $U=\max_{t\in I}\min_i |S_i(t)|$ there are $c,C>0$
depending only on the fixed parameters such that, almost
surely,
\begin{align}
   \PP\{U\le r V\mid\mathcal F\}
       &\le(C r)^{c H} \qquad(r>0)
                           &&\text{for Steinhaus},   \label{eq:lastphase}\\
   \PP\{U\le c V\mid\mathcal F\}
       &\le\e^{-c H}
                           &&\text{for Rademacher}.   \label{eq:lastsign}
\end{align}
Both conventions on the composite values in the
Rademacher case are allowed. For $T\ge\exp(\delta X)$
the same conclusions hold with $H=X/\log X$.
\end{thm}

\begin{proof}
Conditional on $\mathcal F$, every term of
\eqref{eq:full} apart from those at primes in $\pt$
is known. No multiple of a prime in $\pt$ other than
that prime is at most $X$. The remaining prime values
have their independent original law.
Use the sums over $\pt$ as the random rows, with all
other terms included in the shifts $y_i$. By
Proposition~\ref{pr:band}, each mean maximum is comparable
to $V$. Indeed the window in row $i$ has length $|d_i|T$,
and we can use $\delta/2$ in \eqref{eq:band}, or decrease
the constant in the exponential range of large $T$,
to accommodate the fixed speeds. Each $v_i$ is comparable
to $\sqrt{X/\log X}$. Thus \eqref{eq:dimension} is of
order $H$ with either law, and $K_I=2$.
The dimension bound of Section~\ref{sec:powers} now gives
\eqref{eq:lastphase} and \eqref{eq:lastsign}, decreasing
$c$ and increasing $C$ as needed.
\end{proof}

Taking the two speeds $2,3$, all coefficients one and
zero shifts proves \eqref{eq:fullintro}. Taking instead
$b_{in}=(X/n)^{\sigma_i}$ for fixed real $\sigma_i$
gives the level $c X^{-\sigma_i}V$ for weights
$n^{-\sigma_i}$ in row $i$.
For example, on any interval of length $X^\gamma$
with fixed $\gamma>0$, the guaranteed level is of order
$X^{1/2-\sigma_i}$.

\subsection{Many tests on the same realization}

The range of radii in \eqref{eq:lastphase} permits many
choices of speeds and windows on a single sample.
For example fix $A,\gamma>0$ and a finite list of
nonzero speeds. Almost surely, for all sufficiently large
integers $N$, on \emph{every} interval of length $N^\gamma$
in $[-N^A,N^A]$, and for each choice of origins
$u_i\in[-N^A,N^A]$, there is a $t$ giving
\begin{equation}\label{eq:alltimes}
       \left|\sum_{n\le N} f(n)n^{-\ii(u_i+d_i t)}\right|
                            \ge c_{A,\gamma,d}\sqrt N
                                \qquad(1\le i\le k)
\end{equation}
for a Steinhaus $f$.
Indeed each interval contains an interval of length
$N^\gamma/2$ starting at an integer when $N$ is large.
Use a grid of step $1/N$ for each origin. The number
of tests is $O_{A,k}(N^{A+k(A+1)})$. By choosing $r$
small enough in \eqref{eq:lastphase}, the sum of the
failure probabilities over all tests and all $N$ is finite.
Apply Borel--Cantelli. Moving from a grid point costs
at most $\log N$ in each modulus by differentiation.
This proves \eqref{eq:alltimes}.

For an individual full polynomial, much larger maxima are
known in various ranges. For instance Benatar and Nishry
\cite[Theorem~1.1]{BNdir} give exponential gains over
$\sqrt N$ with high probability on $|t|\le N^\gamma$.
Xu and Yang \cite[Theorem~1.1]{XuDir} give a resonance
bound uniform over completely multiplicative unimodular
coefficients in their range. In Theorem~\ref{th:last},
the terms outside $\pt$ may have arbitrary coefficients,
including zero. In this class the scale $V$ cannot be
increased in order, by the upper bound of
Proposition~\ref{pr:band}. How much the scale can increase
when one uses the multiplicative structure in all terms
and still asks for simultaneous large values is a further
question.

\section*{AI assistance and verification}

OpenAI Codex (GPT-6) developed the results, searched the
literature, wrote and reviewed the manuscript, and prepared
the files. No part has been verified and understood by
a human reader.

Lean 4.36.0 with Mathlib checked the even binomial coefficient
bound, the reduction to even powers, \eqref{eq:even} and the
damped two-point inequality used for \eqref{eq:hyper}.
It also checked the propagation of phase errors through
powers and finite sums, the deterministic implication
in \eqref{eq:primeevent} with tolerance $r/12$ given the
individual mean bounds, and the real projection identity
for two choices before taking expectations.

Further formal checks cover the two directions used in
\eqref{eq:affine}, an estimate for a sum of deleted
fluctuations, the flow identity \eqref{eq:reversal} for a
right-invariant probability with a symmetric increment,
and the iteration with and without a rejected part.
Lean also checked the direct induction and
\eqref{eq:weighted}, including the bound
$4\exp(-u^2q/(256\lambda^2))$ for $\PP(B)$ given the
weight bounds and $\PP(A)\ge1/4$. The construction of
the weights and the estimate of $\PP(A)$ are proved in
the text.
In the argument leading to \eqref{eq:iteration}, the bounds
on the mass rejected and the two transition probabilities
are hypotheses of the formal statement. The probabilistic
estimates supplying them, tensorization, simultaneous
selection and the main theorems have not been formalized.

For Table~\ref{tab:prime}, a floating point search supplied
the integers. A separate check used Arb ball arithmetic
\cite{ArbFJ} at
180-bit precision through python-flint 0.9.0 for
\eqref{eq:cert}, the lower bounds in \eqref{eq:twomeans}
and the final numerical probability bound. The integers
and their differences were counted exactly.

 \AddToHook{cmd/bibitem/before}{\setlength{\itemsep}{1pt}\setlength{\parskip}{2pt}}%
 \phantomsection

\end{document}